\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{xcolor,tikz}
\definecolor{ink}{HTML}{16476B}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\newcommand{\PaperTitle}{Integer and Fractional Rank Thresholds for Common Generators of Permutation-Invariant Tensors}
\newcommand{\VersionDate}{30 December 2026}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries \PaperTitle}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace \VersionDate}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\allowdisplaybreaks[1]

\newcommand{\rank}{\operatorname{R}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\MM}{\mathcal M}
\newcommand{\HH}{\mathcal H}
\newcommand{\T}{\mathcal T}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\mathbf d}
\newcommand{\cost}{M_N}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\cnt}{\operatorname{ct}}
\newcommand{\Lrank}{\rank_{\Q}}
\newcommand{\act}{I_+}
\newcommand{\sprice}{\pi}
\newcommand{\gain}{g}

\newcommand{\kap}{\kappa}

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
How many rational rank-one tensors suffice to span all invariant arrays
of asymptotic rank at most $N^s$? We consider simultaneous permutations
of $N$ word positions. One generating set must work over every
characteristic-zero field. Fix the alphabets and $s\ge0$.
For all sufficiently large $N$, finitely many hypergraph exponent
inequalities, including equality, characterize a basis of the
sublevel span. We compare the minimum cost with ordinary ranks
at width $N$.
At every integer $s$ a single rectangular matrix multiplication exponent
determines the cost exponent if at least two alphabets have more than
one letter. With exactly two such alphabets this exponent is constant
between consecutive integers. With three or more, it has
$\Omega(\sqrt n)$ jumps inside every sufficiently large interval $(n,n+1)$.
For exactly three active alphabets, a finite maximum gives the
exponent for every real $s\ge0$. All jumps in this case occur at
rational points. For fixed $0<u<v<1$ and all sufficiently large integers
$n$, there are $\Omega(n^{11/10})$ jumps in $(n+u,n+v)$ and
$O(n^{7/4})$ in $(n,n+1)$. The lower bound improves to
$\Omega(n^{7/6})$ if $(d-1)(d'-1)$ is a square,
where $d,d'$ are the two largest alphabet sizes.
For three binary alphabets the first nonintegral jump is at $9/2$.
For two binary alphabets, subtracting $(N+1)^2$ from the cost at threshold
$N-1$ recovers the ordinary rational rank of square matrix multiplication
of size $N-1$ for $N\ge9$.
\end{abstract}

\section{The optimization problem and the main results}\label{sec:intro}

Two invariant matrices can each have a short rank decomposition and
still need different rank-one terms. We ask how much the decompositions
can share when the input ranges over an entire rank sublevel.
There are two choices to make. One is the space that must be covered.
The other is a set of pure tensors whose span covers that space.
Already for binary words, the second choice leads to the ordinary
rank of square matrix multiplication.
At polynomial thresholds a distinction appears between two and
three legs. With two legs, rounding the threshold exponent down
preserves the cost exponent. A third leg permits a jump halfway
between $4$ and $5$, followed eventually by many jumps in each unit
interval.

Fix $k\ge2$ and finite alphabets $I_i$ of sizes $d_i\ge1$,
$i\in[k]=\{1,\ldots,k\}$. For a positive integer $N$, a word $x_i$ is a function $[N]\to I_i$.
We work with arrays in
\[
 V_N(K)=\bigotimes_{i=1}^k K^{I_i^N}.
\]
An array is invariant if $X((x_i\circ\sigma)_i)=X((x_i)_i)$
for every $\sigma\in S_N$. Its rank $\rank_K(X)$ is the least
number of pure tensors summing to $X$. Its asymptotic rank is
\[
 \alpha_K(X)=\inf_{j\ge1}\rank_K(X^{\boxtimes j})^{1/j},
\]
where the Kronecker power groups the copies of each leg together.
The content $\cnt(x_i)$ is the multiset of the $N$ letters.
Write $\Omega_i(p_i)$ for the words of content $p_i$. We will also
work on a single \emph{block}, with word sets $\Omega_i(p_i)$.

\begin{definition}\label{def:cost}
For real $u\ge1$, let $\cost(u)$ be the minimum size of a finite set
$S\subset V_N(\Q)$ of nonzero pure tensors such that
\[
 X\in \Span_K S
 \quad\text{for every invariant } X\in V_N(K)
 \text{ with }\alpha_K(X)\le u
\]
over every characteristic-zero field $K$. Here rational entries are
mapped to $K$. The same definition gives a block cost $M_{N,p}(u)$.
\end{definition}

The set $S$ is chosen before the field and the input. Its elements
may fail to be invariant. Coordinate tensors guarantee existence.
For precision, one can fix any universe of fields throughout.
Every assertion below holds for each such choice. In particular,
our finite formulas use rational ranks and do not depend on the
choice of universe.

Write
\[
 a_i=d_i-1,\qquad A=\sum_i a_i,\qquad
 n_i=\binom{N+d_i-1}{d_i-1},\qquad L_N=\prod_i n_i .
\]
There are $n_i$ contents on leg $i$ and $L_N$ blocks.
The common basis theorem of \cite[Theorem~1.1]{ITR} gives an
ordered rational pure basis with a prefix bound
$L_N\alpha^{1+\delta_N}$, where $\delta_N\to0$.
The block version has prefactor one. At $u=1$ the full cost
equals $L_N$ for large $N$. At larger thresholds the bound
counts the blocks separately. An improvement requires understanding
which terms can be shared \emph{across} blocks.

\subsection{The graph comparison}

For a finite multihypergraph $H$ on $[k]$, regard repeated edges as
distinct copies. Let $E(i)$ consist of the edges containing $i$.
Its tensor at width $q\ge1$ is
\[
 G_H(q)=\sum_{y:E(H)\to[q]}
             \bigotimes_i e_{y|_{E(i)}} ,
 \qquad
 \tau(H)=\log_2\alpha_{\Q}(G_H(2)).
\]
An isolated vertex has a one-dimensional leg. For $\HH_s$ we
take the graphs $H$ with $\tau(H)\le s$ in which each edge has
at least two vertices, all with $d_i\ge2$. We identify graphs
that differ only in the indexing of edge copies.
For $s\ge0$ it contains the empty graph. It is finite by
Lemma~\ref{lem:width}. Form $H^+$ by adjoining one vertex $0$
and $a_i$ copies of the edge $\{0,i\}$ for each $i$.
The original edges are unchanged.

\begin{theorem}[Common cost at polynomial thresholds]\label{thm:cost}
Fix $s\ge0$. With constants depending only on the alphabets and $s$,
\[
 \cost(N^s)\asymp_{\dd,s}
      \max_{H\in\HH_s}\Lrank(G_{H^+}(N))
     = N^{\Phi_{\dd}(s)+o(1)},\qquad
 \Phi_{\dd}(s)=\max_{H\in\HH_s}\tau(H^+).
\]
In particular $\cost(N^s)=N^{\Phi_{\dd}(s)+o(1)}$.
\end{theorem}

The comparison uses ordinary ranks at the actual width $N$.
We obtain it by determining a basis of the span of the inputs
(Theorem~\ref{thm:span}) and representing all content choices on
a single coefficient leg. The upper bound uses a common system
of letter tests. For the reverse direction we reserve some positions
to encode the contents and others to encode edge labels. One
restriction then recovers all the required slices together.
Using the same projections on every slice matters here because
the generators must be chosen before the contents are known.

The comparison keeps information about finite ranks that may
disappear when taking exponents.

\subsection{Where the exponent changes}

Call leg $i$ active if $a_i>0$. Put $\act=\{i:a_i>0\}$ and $b=|\act|$.
We have $\Phi_{\dd}(0)=A$. If $b<2$, then $\cost(u)=L_N$ for all
$N$ and $u\ge1$, and $\Phi_{\dd}(s)=A$ for every $s\ge0$.
For $b\ge2$ write
\[
 m=\min_{i\in\act}a_i,\qquad R=A-m,\qquad C=mR .
\]
Let $\omega_{\Q}(a,r,c)$ denote the rational rank exponent for
multiplying matrices of dimensions $q^a$ by $q^r$ and $q^r$ by
$q^c$ as $q$ tends to infinity, defined in \eqref{eq:omega}.
For $t\ge0$ put
\begin{equation}\label{eq:envelope}
 \kap(t)=
 \begin{cases}
 A & At\le C,\\
 (C+At)^2/(4Ct) & At>C,\quad (R-m)t<C,\\
 R+t & (R-m)t\ge C .
 \end{cases}
\end{equation}
The last range is empty when $R=m$.

\begin{theorem}[Integer thresholds]\label{thm:integer}
Suppose $b\ge2$. For every integer $r\ge0$ and real $s\ge0$,
\[
 \Phi_{\dd}(r)=\omega_{\Q}(m,r,R)=\kap(r),\qquad
 \kap(\lfloor s\rfloor)\le\Phi_{\dd}(s)\le\kap(s).
\]
For $b=2$ the lower bound is always attained. For every $b\ge2$
and $s>0$ we have $\Phi_{\dd}(s)<A+s$.
\end{theorem}

Thus only two statistics of the alphabets enter the integer formula.
At an integer threshold $r$, one maximizer consists of $r$ copies
of the edge on all active legs. Grouping summands in a rank
decomposition proves this assertion about the exponent directly.
The finite comparison in Theorem~\ref{thm:cost} still uses all
eligible ordinary ranks.
To evaluate the augmented graph, we apply weighted
graph bounds of Zhou \cite{Zhou} and the rectangular exponent formula
of Vassilevska Williams \cite{VW}. The upper bound tests a quadratic
inequality with a variable weight on the new vertex. The matching
lower bound separates a lightest leg from the other active legs.

On a bounded interval $\Phi_{\dd}$ is a nondecreasing right-continuous
step function. A jump at $t>0$ means that its value there strictly
exceeds its left limit. We first take the limit in word length at each
fixed $s$. All estimates as $s$ increases concern the resulting function.
We do not assume uniformity for $s=s(N)$.

\begin{theorem}[Fractional thresholds]\label{thm:fractional}
If $b=3$ and all active alphabets are binary, the first nonintegral
jump of $\Phi_{\dd}$ is at $9/2$, from $6$ to $49/8$.
For every $b\ge3$ and every sufficiently large integer $n$, the
open interval $(n,n+1)$ contains $\Omega_{\dd}(\sqrt n)$ jumps, and
\[
  0\le s+R-\Phi_{\dd}(s)=O_{\dd}(s^{-1/2})\qquad(s\to\infty).
\]
When $b=3$, the deficit at $s=n+\theta$ is
$\Theta_{\dd,\theta}(n^{-1/2})$ for every fixed $0<\theta<1$.
The initial constant interval to the right of $n$ then has length
$\Theta_{\dd}(n^{-1})$.
\end{theorem}

A triangle with adjustable multiplicities produces the many jumps.
To see that the error has the stated order for three active legs,
we remove one copy of each of the six pairs on the augmented vertex
set. This forces a loss that persists even after maximizing over
the admissible graphs. Sections~\ref{sec:integral}--\ref{sec:fraction}
give the proofs and quantitative bounds.

For $b=3$, order the positive $a_i$ as $m\le q\le p$.
Theorem~\ref{thm:three-exact} gives a finite maximum for every
real $s\ge0$ and shows that all jump locations are rational.
The initial plateau has length $pq/n+O_{\dd}(n^{-3/2})$
by Theorem~\ref{thm:three-leading}. For every fixed $0<u<v<1$
and every sufficiently large integer $n$, Theorem~\ref{thm:superlinear}
gives $\Omega_{\dd,u,v}(n^{11/10})$ jumps in $(n+u,n+v)$
and $O_{\dd}(n^{7/4})$ in $(n,n+1)$. When $pq$ is a square
the lower bound improves to $\Omega_{\dd,u,v}(n^{7/6})$.

\subsection{An exact finite formula}

For positive integers $a,b,c$ put
\[
 \MM(a,b,c)=\sum_{p=1}^{a}\sum_{j=1}^{b}\sum_{r=1}^{c}
           e_{p,r}\otimes e_{p,j}\otimes e_{r,j}.
\]
We use this ordering of the coefficient leg and the two inputs
for matrix multiplication.

\begin{theorem}[First two matrix transitions]\label{thm:first}
Suppose $k=2$. If either alphabet has size one, then
$\cost(u)=n_1n_2$ for every $N$ and every $u\ge1$.
For the rest of the theorem assume $d_1,d_2\ge2$. Put
\[
 h=N-1,\qquad
 m_i=d_i\binom{N+d_i-2}{d_i-1}-n_i,\qquad
 D_N=\frac{N(N-3)}{2}.
\]
If $N\ge\max(9,2+\min(d_1,d_2))$, then simultaneously for all real
$1\le u<D_N$,
\[
 \cost(u)=
 \begin{cases}
 n_1 n_2 & 1\le u<h,\\
 n_1 n_2+\Lrank(\MM(m_1,h,m_2)) & h\le u<D_N.
 \end{cases}
\]
There are strict increases at both $h$ and $D_N$. One ordered rational pure basis
attains both minima by prefixes throughout these intervals.
For each fixed $\eps>0$ the range eventually includes every
$1\le u\le N^{2-\eps}$.
\end{theorem}

For two binary alphabets and $N\ge9$ this says
\begin{equation}\label{eq:binary}
 \cost(N-1)=\cost(N)=(N+1)^2+\Lrank(\MM(N-1,N-1,N-1)).
\end{equation}
Thus for all $h\ge8$ the finite rank of size-$h$
square multiplication can be recovered by subtracting $(h+2)^2$
from $M_{h+1}(h)$. This reduction leaves the numerical value of
the finite rank open. We give two proofs with different inputs.
Section~\ref{sec:first} gives a direct coordinate argument up to a
sufficient cutoff for large $N$. Section~\ref{sec:matrix-all}
uses the representation theory of $S_N$ to obtain the sharp endpoint
and to describe the cost at every threshold as a single tensor rank.

In the matrix case with $d_1,d_2\ge2$, fix an integer $j\ge1$.
For fixed $c>0$ and all sufficiently large $N$, the threshold
$cN^j$ admits at least one partition with $j$ boxes below the
first row exactly when $c\ge1/j!$.
Other shapes in that layer have their own cutoffs
\eqref{eq:layer}. For every fixed $c\ge1/j!$, the cost
$\cost(cN^j)$ eventually exceeds $\cost(N^{j-1})$,
even if the two exponents in Theorem~\ref{thm:coefficient} agree.
We also use the sharp
matrix range on flattenings of tensors with more legs.
Section~\ref{sec:multi} gives a basis below $D_N$ when
$N\ge\max(9,2+\max_i d_i)$. One cubic asymptotic rank remains
in the basis criterion. We prove strict increases in cost at
$h$ and $D_N$ for $b\ge2$ in this range.

\subsection{One order for all thresholds}

Let $\mu(u)$ denote either of the two costs in Definition~\ref{def:cost}.
For an ordered rational pure basis $B$ of the ambient tensor space,
write $P_B(u)$ for the length of the shortest prefix whose span
covers all admissible inputs at threshold $u$.

\begin{theorem}[A common order]\label{thm:order}
At every length there is a basis $B$ with
\[
  \mu(u)\le P_B(u)<4\mu(u)\quad(u\ge1),\qquad
  P_B(u)=\mu(1)\quad\text{whenever }\mu(u)=\mu(1).
\]
On full words a single sequence $(B_N)$ therefore achieves
$P_{B_N}(N^s)=N^{\Phi_{\dd}(s)+o(1)}$ for every fixed $s\ge0$.
\end{theorem}

The starting length in an exponent estimate may depend on $s$.
The sequence of bases does not. This construction is separate
from the two-interval optimization in Theorem~\ref{thm:first}.
Section~\ref{sec:order} also gives
the original relative estimate for these orders. We leave the best
possible factor in the theorem undetermined.

\paragraph{Related work.}
We use the subspace rank identity of Buczy\'nski and Landsberg
\cite[Theorem~2.5]{BL} in elementary linear form. Graph tensors
and their exponents have a substantial literature, including
\cite{CVZ} and the weighted setting of \cite[Lemma~2.31]{Zhou}.
The input from \cite{ITR} is the short incidence expansion, its
extraction estimates and the previous common basis theorem.
The new steps concern the exact sublevel span and the simultaneous
upper and lower comparisons across contents. In the matrix case
the trivial and standard representations of $S_N$ motivate the
two blocks. We give a coordinate proof and use a projection with
a large kernel to justify the addition of costs. For the
corresponding direct-sum bound on matrix spaces compare
\cite[Lemma~3.5]{BPR}. The nested unions in Section~\ref{sec:order}
parallel the doubling argument for online bidding
\cite[Theorem~1(a) and Lemma~3]{CKNY}. The weighted bounds
of \cite{Zhou} give constraints for each spectral point. We use
them to evaluate a star with a shared label and then exploit the
integrality of the original edge multiplicities. This last step is
essential for the location and frequency of jumps.

Wang, Cao, Li and Gao \cite[Corollary~6(i)]{WCLG}
determine the exponents of weighted graphs on four
active vertices by grouping them into three classes.
Our threshold problem also varies the underlying hypergraph
subject to an input rank constraint. In particular, even on three
active leaves the augmented tensor may carry a three-way label.

\section{From simultaneous coverage to rational subspace rank}\label{sec:cost}

For a subspace $W$ of a finite tensor space over $K$, let
$\rho_K(W)$ be the least number of nonzero pure tensors whose
span contains $W$. We recall the rank part of
\cite[Theorem~2.5]{BL}, stated there in a complex projective
setting. The argument below works over any field.

\begin{lemma}\label{lem:slices}
For every finite family $(X_b)_{b\in J}$ spanning $W$,
\[
  \rho_K(W)=\rank_K\left(\sum_{b\in J}e_b\otimes X_b\right).
\]
The space $K^J$ forms a single leg, even for a product index $J$.
Independent linear injections on the original legs preserve this
cost.
\end{lemma}
\begin{proof}
Contract the first leg of a rank decomposition against each coordinate
functional. The remaining factors give a common generating set
for the slices. Discard zeros and repeated generators.
Conversely, write $X_b=\sum_{Y\in S}c_{b,Y}Y$ for a minimum covering
set $S$. Then
\[
 \sum_{b\in J}e_b\otimes X_b
  =\sum_{Y\in S}\left(\sum_{b\in J}c_{b,Y}e_b\right)\otimes Y.
\]
Each summand is pure or zero. For the final assertion apply the
injections, then apply their left inverses in the reverse direction.
Both operations can only decrease the rank of the displayed tensor.
\end{proof}

For either word setting let $W(u)$ be the rational span of all arrays
$f\circ X$ obtained by applying a single $\Q$-linear functional
$f:K\to\Q$ to every coordinate of an admissible input $X$ at
threshold $u$. Both $K$ and $f$ vary. A minimum over rational
generators must account for the possibility that $X$ has entries
in a larger field.

\begin{lemma}\label{lem:hull}
A finite rational set $S$ spans all admissible inputs after scalar
extension if and only if
$W(u)\subseteq\Span_{\Q} S$. Consequently
$\mu(u)=\rho_{\Q}(W(u))$. A rational invariant with
$\alpha_{\Q}\le u$ belongs to $W(u)$. Moreover $W(u)$ is the
intersection of all rational subspaces whose scalar extensions
cover the inputs.
\end{lemma}
\begin{proof}
Applying $f$ to $X=\sum_{Y\in S}c_Y Y$ gives
$f\circ X=\sum_{Y\in S} f(c_Y)Y$. Conversely, take a rational
vector space basis of $K$. The finitely many entries of $X$ involve
only finitely many of its basis vectors. Use the associated coordinate
functionals to express $X$ as a $K$-linear combination of its rational
projections.

For a rational invariant $X$, applying $\Q\to K$ to the invariance
equalities gives the same equalities over $K$, both on full words
and on a block. Asymptotic rank is unchanged
\cite[Section~7]{ITR}. In particular, take a copy of $\Q$ in the
chosen universe and use the inverse isomorphism for $f$.
This recovers $X$ in $W(u)$ whenever $\alpha_{\Q}(X)\le u$.
Applying the criterion to a rational basis of each subspace shows
that the covering subspaces are exactly those containing $W(u)$.
\end{proof}

We will use a simple observation on lists. Given nested finite sets
of pure tensors, scan the new vectors at each stage, skipping each
vector already in the span. Finish with coordinate tensors in the
same manner. This gives a rational pure basis. For every stage the
prefix of length at most the size of that stage's set spans it,
also after extension of scalars. This is the basis selection used
in \cite[Section~15]{ITR}. In particular the minimum for one
threshold can always be realized by a basis prefix.

\section{The span at a closed threshold}\label{sec:span}

\subsection{Width and powers}

In the formalization, leg $i$ of $G_H(q)$ stores $y|_{E(i)}$
in the full list of edge slots, with a fixed dummy digit in every
nonincident slot. This stores the
tensor in a larger space by coordinate injections. Such injections
preserve both ranks by the coordinate left inverses. We use
$\rank\ge\alpha$ and monotonicity of both ranks under products of
linear maps. For the latter assertion apply the maps to a pure
decomposition, and repeat with their powers.

\begin{lemma}\label{lem:width}
For a multihypergraph $H$ with nonempty edges, both ranks are
nondecreasing in the positive integer width over any field, and
\[
 \rank_K(G_H(qr))\le \rank_K(G_H(q))\rank_K(G_H(r)).
\]
For every characteristic-zero field $K$ and every $q\ge1$,
\[
 \alpha_K(G_H(q))=q^{\tau(H)},\qquad
 \Lrank(G_H(q))=q^{\tau(H)+o(1)}\quad(q\to\infty).
\]
If every edge has at least two vertices and $H$ has $k$ vertices,
then $2|E(H)|/k\le\tau(H)\le |E(H)|$.
\end{lemma}
\begin{proof}
A smaller digit set embeds in a larger one taking dummy to dummy.
Select the corresponding local coordinates. Every digit is visible
at some vertex, so only assignments in the smaller set survive.
Splitting a digit in $[qr]$ into a pair identifies the larger tensor
with the Kronecker product after local reindexing. This proves
the ordinary rank inequality.

Write $b=\alpha_{\Q}(G_H(2))$ and $v=\alpha_{\Q}(G_H(q))$.
Both are at least one since assigning the dummy everywhere gives
a nonzero entry. For $2^j\le q^\ell<2^{j+1}$, the power identity
for asymptotic rank gives
\[
 b^j\le v^\ell\le b^{j+1}.
\]
For $j=0$ the lower comparison uses the width-one tensor, of rank one.
The same inequalities hold for $(q^{\tau(H)})^\ell$.
The ratio in either direction is at most $b$ for every $\ell$,
so $v=q^{\tau(H)}$. Extension of the rational field leaves
asymptotic rank unchanged \cite[Section~7]{ITR}.

For $\eta>0$, ranks of the $j$th powers of $G_H(2)$ are bounded
by $C_\eta 2^{j(\tau(H)+\eta)}$. Indeed one power beats this
geometric rate by the infimum definition, and submultiplicativity
handles the finitely many remainders. Rounding $q$ up to a dyadic
width gives the same estimate with $2q$ in place of $2^j$.
Use $\eta=\eps/2$, absorb the constant into $q^{\eps/2}$, and
use $\alpha\le\rank$ for the reverse bound.

Finally the defining sum gives $\tau(H)\le |E(H)|$. Flattening at
vertex $i$ gives $2^{|E(i)|}$ independent rows at width two,
since every incident digit is visible on a second vertex. The same
argument for powers bounds $\tau(H)$ below by every $|E(i)|$,
whose sum is at least $2|E(H)|$. This is the volume bound of
\cite[Proposition~12.4]{ITR}.
\end{proof}

Thus the edge count in $\HH_s$ is at most $ks/2$. In particular
$\HH_0$ contains only the empty graph. In its augmentation all
edges meet vertex $0$, so the defining sum and that flattening
give exponent $A$.

\subsection{Incidence counts}

Fix a content tuple $p$ and a reference letter $z_i\in I_i$ on each
leg. A request of type $v\in\prod_i I_i$ asks for the letter $v_i$
at a common position on the legs with $v_i\ne z_i$. These are its
participants. A multiplicity vector $m=(m_v)_v$ gives $m_v$ copies
of each request. Each used type must have at least two participants.
Let $H(z,m)$ have one edge per copy, with its participants as
vertices, and put $|m|=\sum_v m_v$.

\pagebreak[3]
On a tuple of words of contents $p$, the array $E_{p,z,m}$ counts
the following choices. For each $v$ take an \emph{unordered} set of
$m_v$ positions meeting its requests. Types sharing a participant
must use disjoint sets. Interpret the resulting integer in $K$.
Call $m$ feasible if some word tuple and some such choice exist.
We also write $E_{p,z,m}$ for the extension by zero off this block.
The empty request list gives the indicator of the block.

\begin{lemma}\label{lem:digit}
Over any field, for $N\ge1$, $E_{p,z,m}$ is invariant and is
the image of $G_{H(z,m)}(N)$ under a product of linear maps.
In particular,
\[
 \rank_K(E_{p,z,m})\le\rank_K(G_{H(z,m)}(N)),\qquad
 \alpha_K(E_{p,z,m})\le\alpha_K(G_{H(z,m)}(N)).
\]
\end{lemma}
\begin{proof}
Permuting positions permutes the valid choices of sets bijectively.
In the encoding of \cite[Proposition~12.3]{ITR}, use the injection
$j\mapsto(*,j)$ into a singleton times $[N]$. The high-digit
multisets are forced, so the sum over them has one term.

Explicitly, order each possible set of positions of each type once
and use this same convention on all legs. The map on leg $i$ sends
a digit tuple to the indicator of words of content $p_i$ passing
three tests. For each type involving $i$, the digits must list
a set in the chosen order. All requested positions on this leg
must be distinct. Each must carry the specified letter. Only digits
visible to $i$ enter these tests. Every valid choice contributes
once, also for repeated types. Including the content test implements
extension by zero. This proves both inequalities.
\end{proof}

\subsection{The exact list}

Call $z$ frequent for $p$ if $z_i$ occurs at least
$\lfloor N/d_i\rfloor$ times in $p_i$ for each $i$.
Choose such a $z(p)$ separately for every block by averaging.
Our description allows the choice to depend on the entire tuple $p$.
The following two results from \cite[Corollary~13.4 and
Proposition~13.1]{ITR} are the inputs to the argument.
Write $B=2^k\sum_i d_i$.
\begin{enumerate}
\item For each integer $D\ge0$, at all sufficiently large lengths,
every invariant on a block with $\alpha_K(X)\le N^D$ in
characteristic zero is a linear combination of feasible
$E_{p,z,m}$ with $|m|\le kD$. This holds uniformly for all blocks,
fields and frequent choices.
\item Fix a block $p$, a frequent reference tuple $z$ for $p$
and an integer $U\ge1$. Over any field $K$, let
$X=\sum_{m\in S}c_m E_{p,z,m}$ with $S$ a finite set of feasible
multiplicity vectors, each satisfying $|m|\le U$ and $c_m\ne0$.
For every $m\in S$ we have
\[
 \alpha_K(G_{H(z,m)}(q))\le\alpha_K(X)
 \quad\text{whenever }q\ge1,\quad BUq\le N.
\]
The extraction first treats a coordinatewise maximal element of
the support. Every supported vector lies below such an element.
Fixing the surplus digits gives the bound for the smaller vector.
For the same $p,z$, the full list of feasible $E_{p,z,m}$
with $|m|\le U$ is linearly independent over $K$ when $BU\le N$.
\end{enumerate}

\begin{theorem}[Basis of the sublevel span]\label{thm:span}
Fix $s\ge0$. For all sufficiently large $N$, over every
characteristic-zero field $K$, for every frequent choice $z(p)$, the linear
span of invariant inputs with $\alpha_K(X)\le N^s$ has basis
\begin{equation}\label{eq:list}
 \left(E_{p,z(p),m}\ \middle|\ p\text{ any block},\
 m\text{ feasible},\ \tau(H(z(p),m))\le s\right).
\end{equation}
Each list member itself meets the threshold. Keeping one $p$ gives
the corresponding assertion on a prescribed block. Over $\Q$ the
full list also spans $W(N^s)$ of Lemma~\ref{lem:hull}. Hence
\[
 \cost(N^s)=\Lrank\left(\sum_{(p,m)\text{ in }\eqref{eq:list}}
                      e_{p,m}\otimes E_{p,z(p),m}\right).
\]
\end{theorem}
\begin{proof}
By Lemmas~\ref{lem:digit} and \ref{lem:width},
$\alpha_K(E_{p,z,m})\le N^{\tau(H(z,m))}$, with coefficient one.
This gives membership even for equality in the exponent condition.

Conversely take $D=\lceil s\rceil$, $U=\max(1,kD)$ and
$q=\lfloor N/(BU)\rfloor$. Restricting the input to a block
preserves invariance and can only decrease asymptotic rank.
Apply the short expansion on the block and remove zero
coefficients. Extraction gives, for each remaining $m$,
\[
 q^{\tau(H(z,m))}\le N^s .
\]
There are only finitely many $(z,m)$ with $|m|\le U$.
If $\tau=\tau(H(z,m))>s$, then for $N\ge BU$ this inequality
forces $N^{\tau-s}\le(2BU)^\tau$, impossible for large $N$.
Taking the largest of finitely many cutoffs proves the containment
uniformly. The zero input needs no terms.

Every member of \eqref{eq:list} has $|m|\le ks/2$, so independence
on each block follows from extraction. Extension by zero preserves
both ranks by restriction back to the block. It gives disjoint
supports across blocks, and summing the extended restrictions
recovers the input. Finally the counts over every $K$ are obtained
by scalar extension of the rational counts. Lemma~\ref{lem:hull}
now gives both inclusions for $W(N^s)$, and Lemma~\ref{lem:slices}
gives the formula for the cost.
\end{proof}

\section{Recovering all contents at once}\label{sec:star}

We prove Theorem~\ref{thm:cost}. For finite index sets $P_i$,
introduce the tensor
\begin{equation}\label{eq:joint}
 \T_H(P;q)=
  \sum_{p\in\prod_i P_i}\ \sum_{y:E(H)\to[q]}
        e_p\otimes\bigotimes_i e_{(p_i,y|_{E(i)})}.
\end{equation}
Fixing the first coordinate to $p$ gives a slice. If
$P_i=[q]^{a_i}$, grouping the $a_i$ new edge digits gives exactly
$G_{H^+}(q)$ up to local reindexing and dummy slots. The first
leg contains the entire tuple $p$. Splitting it into $k$ legs
would change the optimization problem.

For any $z$, every graph whose edges each contain at least two vertices,
all with $d_i\ge2$, has a presentation $H(z,m)$. Choose a letter
other than $z_i$ on each nontrivial leg. For each edge use these
letters at its vertices and $z_i$ elsewhere. Count equal types with
multiplicity. Conversely, every request list satisfies these edge
conditions. Its graph $H(z,m)$ belongs to $\HH_s$ exactly when
$\tau(H(z,m))\le s$. Reindexing copies preserves both ranks even
after augmentation, so we may maximize over the finite list of
pairs $(z,m)$ satisfying this bound.

\subsection{A common map for the upper bound}\label{sec:upper}

Fix a pair $(z,m)$ in this list. Use all content sets for $P_i$,
so $|P_i|=n_i$, and take $q=N$. Apply the tests of
Lemma~\ref{lem:digit} to the edge digits on each leg, testing
content against the local label $p_i$. These maps work for
every $p$. Their slices include all members of \eqref{eq:list}
assigned to this pair, even for references depending on other legs.
Discard the unused slices.

Recording the counts of the $a_i$ nonreference letters gives an
injection of $P_i$ into $\{0,\ldots,N\}^{a_i}$. For $N\ge1$ these
labels fit in $[2N]^{a_i}$, also when $a_i=0$. Selecting the required
labels and the first $N$ edge digits realizes \eqref{eq:joint} as
a restriction at width $2N$. By Lemmas~\ref{lem:slices} and
\ref{lem:width} the group costs at most
\[
 \Lrank(G_{H^+}(2N))
 \le \Lrank(G_{H^+}(2))\,\Lrank(G_{H^+}(N)).
\]
Taking the union of the covers and summing over the fixed list gives the upper bound.

\subsection{Private positions for the lower bound}\label{sec:lower}

Fix $H=H(z,m)\in\HH_s$ and put $t=|m|$, $D=2(t+A+1)$,
$q=\lfloor N/D\rfloor$. Assume $N\ge D$. Allocate pairwise disjoint
domains of $q$ positions each, one per edge copy and one per pair
$(i,a)$ with $a\in I_i\setminus\{z_i\}$. They fit since
$(t+A)q\le N/2$. The second kind are private to a leg.
Figure~\ref{fig:domains} illustrates the selection.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=0.39cm,y=0.67cm,font=\small]
 \foreach \i/\label in {0/{e_1},1/{e_2},2/{e_3},3/{(1,1)},4/{(2,1)},5/{(3,1)}} {
   \node at (5*\i+2,3.1) {$\label$};
   \foreach \j in {0,1,2} {
     \draw[black!65] (5*\i,\j) rectangle ++(4,0.68);
     \foreach \r in {1,2,3} \draw[black!40] (5*\i+\r,\j) -- ++(0,0.68);
   }
 }
 \foreach \j/\i in {0/3,1/2,2/1} \node[left] at (-.25,\j+0.34) {leg $\i$};
 \foreach \x/\y in {1/2,1/1,8/2,8/1,12/1,12/0}
    \fill[ink] (\x+.5,\y+.34) circle[radius=2.7pt];
 \foreach \x/\y in {15/2,16/2,20/1,25/0,26/0,27/0}
    \fill[black!65] (\x+.18,\y+.14) rectangle ++(.64,.40);
 \draw (0,-.2) -- ++(0,-.17) -- ++(14,0) -- ++(0,.17);
 \draw (15,-.2) -- ++(0,-.17) -- ++(14,0) -- ++(0,.17);
 \node at (7,-.8) {edge domains};
 \node at (22,-.8) {private domains};
\end{tikzpicture}
\caption{A selection for binary legs at width four. Dots mark the
letter $1$ in domains of the edges $12,12,23$, respectively.
Squares encode the private counts $2,1,3$. Blanks carry $0$.
Unused positions are omitted. Moving one of the two dots in
$e_1$ to a different slot in that domain preserves the contents
but breaks agreement on that edge.}\label{fig:domains}
\end{figure}

On leg $i$ select words indexed by a tuple
$p_i\in\{0,\ldots,q-1\}^{I_i\setminus\{z_i\}}$
and digits $y_{i,e}\in[q]$ for incident edges $e$.
Begin with $z_i$ everywhere. In the domain of an incident edge
of type $v$, place $v_i$ at digit $y_{i,e}$. In private domain
$(i,a)$ place $a$ on the first $p_{i,a}$ positions. For $a\ne z_i$, its multiplicity
in the selected word is
\[
 p_{i,a}+\#\{e:\text{the type of }e\text{ has }i\text{th letter }a\}.
\]
The content, say $c_i(p_i)$, determines $p_i$ and is independent
of the incident digits. These digits are read off their separate
domains, so the local selection is injective.

For each $p$ use the tensor $E_{c(p),z,m}$, extended by zero.
Choosing agreeing digits proves feasibility. Lemmas~\ref{lem:digit}
and \ref{lem:width} give
$\alpha_{\Q}(E_{c(p),z,m})\le N^{\tau(H)}\le N^s$ without requiring
$z$ to match the choice in \eqref{eq:list}. Thus this rational
invariant belongs to $W(N^s)$ by Lemma~\ref{lem:hull}.
On the selected words its value vanishes on any content
mismatch. At matching contents it is precisely the indicator that
the digits agree within every edge.

To see why, first label the requests. A request
needs at least two participants and so cannot use a private position.
Each leg $i$ has exactly $|E(i)|$ nonreference positions in edge
domains, all required by its $|E(i)|$ incidences. Every edge
domain must therefore be used. Even two disjoint requests sharing
a domain would leave one domain unused. The $t$ requests use the $t$
domains bijectively. A domain's unique request must involve all
its vertices and match their prescribed letters. No further vertex
can participate there. Hence the digits must agree and the types
must coincide. Conversely, agreement allows each copy to use
its own domain. Permutations within each type give exactly
$\prod_v m_v!$ labelled choices, or one unlabelled choice.
This reasoning includes repeated types, isolated vertices and
the empty assignment.

The same selected coordinates work for every $p$. We have recovered
all slices of $\T_H(([q]^{a_i})_i;q)$ after identifying the private
labels with $[q]^{a_i}$. Local projection of a common pure generator
gives a pure tensor or zero. Lemmas~\ref{lem:slices} and
\ref{lem:hull} yield
\[
 \Lrank(G_{H^+}(q))\le\cost(N^s).
\]
As $N\le2Dq$, Lemma~\ref{lem:width} gives
\[
 \Lrank(G_{H^+}(N))
 \le \Lrank(G_{H^+}(2D))\,\cost(N^s).
\]
Take the largest constant over the finite list. Together with the
upper bound this proves the first comparison in
Theorem~\ref{thm:cost}. Lemma~\ref{lem:width} applied to the
finite maximum proves the exponent statement.
\hfill$\square$

\section{The first increase for matrices}\label{sec:first}

We begin with a direct proof for large $N$. For two legs, tensor rank and
asymptotic rank both equal matrix rank. Indeed a basis of the column
space provides a decomposition with that many terms, and the column
flattening bounds asymptotic rank from below by the same number.
We first find coordinates for the entire sublevel span. Then we
measure the cost of covering that span by rank-one matrices.

\subsection{Reducing the support}\label{sec:reduce}

Set $q_N=\lfloor N/(16(d_1+d_2))\rfloor$. In this section
we prove the two formulas and the prefix assertion of
Theorem~\ref{thm:first} on $1\le u<q_N^2$ for all sufficiently
large $N=h+1$. Choose frequent references
$z_i(p_i)$ depending only on the individual contents and occurring
in those contents. Let $X$ be an invariant matrix of rank
$u'<q_N^2$ over a field of characteristic zero. Its restriction
to each block is invariant and has rank at most $u'$.
Since $u'< N^2$, every multiplicity vector in the short expansion
with $D=2$ has total size at most four. Extraction at width $q_N$ is allowed because
$B=4(d_1+d_2)$ and $4Bq_N\le N$. Every edge joins both legs,
so its graph with $|m|$ edges gives an identity matrix of size
$q_N^{|m|}$. Consequently each supported $m$ satisfies
$q_N^{|m|}\le u'<q_N^2$, forcing $|m|\le1$.
As usual a zero restriction needs no support.

For one leg let $c_p(x)=[\cnt(x)=p]$, where brackets denote
indicators. In addition to $c_pc_r\tr$ the only possible
terms on block $(p,r)$ are the overlaps
\[
 C_{p,a;r,b}(x,y)=c_p(x)c_r(y)\sum_{j=1}^N[x(j)=a][y(j)=b].
\]
Here $a,b$ are present letters different from the respective
references. With a single request, choosing its position accounts
for the entire overlap.

\subsection{Common coordinates}\label{sec:coords}

On one leg of size $d$, let $\mathcal D$ consist of the pairs
$(p,a)$ of a content and a present nonreference letter. All pairs
of a content and a present letter correspond bijectively to a letter
and a content of length $N-1$, by deleting one copy of that letter.
Remove one reference pair per content to get
\[
 |\mathcal D|=d\binom{N+d-2}{d-1}-\binom{N+d-1}{d-1}.
\]
Thus $|\mathcal D_i|=m_i$. It is positive when $N,d\ge2$, by
taking a content with two distinct letters.

For a pair $(p,a)$ write $p_a$ for the multiplicity of $a$.
Start both matrices $L_i$ with the content indicators $c_p$.
For each $(p,a)\in\mathcal D_i$ and $1\le j\le h$, append
$F_{p,a,j}$ on leg 1 and $G_{p,a,j}$ on leg 2, where
\begin{align*}
 F_{p,a,j}(x)&=c_p(x)\big([x(j)=a]-[x(N)=a]\big),\\
 G_{p,a,j}(x)&=c_p(x)\big([x(j)=a]-p_a/N\big).
\end{align*}
This choice factors each centered overlap into a sum of $h$ terms.

\begin{lemma}\label{lem:coords}
Each $L_i$ is a rational injection and remains injective in
characteristic zero. For every admissible pair of pairs,
\[
 \sum_{j=1}^h F_{p,a,j}G_{r,b,j}\tr
    =D_{p,a;r,b}
    \coloneqq C_{p,a;r,b}-\frac{p_a r_b}{N}c_pc_r\tr .
\]
\end{lemma}
\begin{proof}
In a linear relation fix $(p,a)$ and denote its $h$ coefficients
by $v_j$. Take a word in block $p$ with $a$ at $j$ and the reference
at $N$. Such a word exists by permuting a representative.
Subtract the relation evaluated on the word with those letters
exchanged. Other letter columns cancel. For the $G$ columns this
gives $v_j=0$. For the $F$ columns it gives
$v_j+\sum_\ell v_\ell=0$. Summing over $j$ gives
$N\sum_\ell v_\ell=0$, hence again all $v_j=0$. Only the disjoint
content indicators remain, and each content has a representative.

For the identity work on block $(p,r)$ and put $x_j=[x(j)=a]$,
$y_j=[y(j)=b]$. The summand $(x_j-x_N)(y_j-r_b/N)$ vanishes
at $j=N$. In the sum through $N$ the $x_N$ term cancels since
$\sum_j y_j=r_b$. The remaining sum is
$\sum_j x_jy_j-p_a r_b/N$, as required. Off the block both
sides vanish.
\end{proof}

Let $A_0$ and $D_0$ vary over matrices of sizes $n_1\times n_2$
and $m_1\times m_2$. The span of the block indicators and overlaps
is precisely the set of matrices
\begin{equation}\label{eq:blocks}
 L_1
 \begin{pmatrix}A_0&0\\0&D_0\otimes I_h\end{pmatrix}
 L_2\tr .
\end{equation}
Indeed the images of the matrix units are the indicators and the
centered overlaps of Lemma~\ref{lem:coords}. Applying left inverses
recovers the middle matrix, so the injections preserve its rank.
The column space of the middle matrix
is a direct sum of the column space of $A_0$ and $h$ copies of the
column space of $D_0$, grouped by their position index. Its rank is
\[
 \rank_K(A_0)+h\rank_K(D_0).
\]
In particular $D_0=0$ below $h$. Each indicator is invariant of
rank one. At $u=h$ every centered overlap is available, since each
is invariant and has rank $h$. Thus for $1\le u<h$ the sublevel
span consists of \eqref{eq:blocks} with $D_0=0$. For
$h\le u<q_N^2$ it consists of all of \eqref{eq:blocks}.
This describes the spans. Individual matrices still have to meet the rank bound. The witnesses are rational and
their scalar extensions are the displayed functions, so the same
descriptions over $\Q$ give $W(u)$.

\subsection{The cost of the two blocks}\label{sec:projection}

The indicators are independent by disjointness. Below $h$ they
give the optimal $n_1n_2$ terms. For the second block, gathering
the slices $E_{a,b}\otimes I_h$ indexed by matrix units
$E_{a,b}$ of size $m_1\times m_2$ gives precisely
$\MM(m_1,h,m_2)$. Here $a,b$ index the marked pairs in the two
sets $\mathcal D_i$. By Lemma~\ref{lem:slices} a cover for these
slices of size $\Lrank(\MM(m_1,h,m_2))$ suffices. Apply the
injections and adjoin the indicators.

Conversely, let $V$ be the span of $t$ pure matrices covering
both blocks. Apply left inverses of the $L_i$ and keep the
bottom-right block. This map $\pi$ sends each generator to a
pure matrix or zero. Its kernel on $V$ contains the $n_1n_2$
independent indicators, so $\dim\pi(V)\le t-n_1n_2$.
Choose a basis of $\pi(V)$ among the projected generators.
It covers all $E_{a,b}\otimes I_h$, so
Lemma~\ref{lem:slices} forces its size to be at least
$\Lrank(\MM(m_1,h,m_2))$. This proves the cost formula.
These optimal covers are nested, so the basis selection in
Section~\ref{sec:cost} attains both costs in a single order.

The multiplication tensor has a nonzero entry since both $m_i$
and $h$ are positive. Also $N^{2-\eps}<q_N^2$ eventually for
every fixed $\eps>0$, since $q_N\ge N/(32(d_1+d_2))$ once
$N\ge16(d_1+d_2)$. In particular the interval includes $h$ and $N$
eventually. With two binary alphabets the counts simplify to
$n_i=N+1$, $m_i=N-1$, proving \eqref{eq:binary} for large $N$.

If one leg has just one word, the other leg's words of each
content form a single orbit. Every invariant is then constant
on each block. The indicators give both bounds at every length
for $u\ge1$, completing the coordinate argument.\hfill$\square$

\section{Matrix costs at all thresholds}\label{sec:matrix-all}

We now fix a length $N$ and two alphabets. For a partition
$\lambda\vdash N$, let $f_\lambda$ be the dimension of its Specht
module $S^\lambda$ and put $b_{i\lambda}=s_\lambda(1^{d_i})$,
the Schur polynomial evaluated at $d_i$ ones. Write
\[
 \Lambda(u)=\{\lambda\vdash N:f_\lambda\le u,\
                          b_{1\lambda}b_{2\lambda}>0\},\qquad
 T_\lambda=\MM(b_{1\lambda},f_\lambda,b_{2\lambda})
\]
for the allowed labels and, on their support, the associated
multiplication tensors.

\begin{theorem}\label{thm:schur}
For every $u\ge1$,
\[
 \cost(u)=\Lrank\left(\bigoplus_{\lambda\in\Lambda(u)}T_\lambda\right),
 \qquad
 \dim_{\Q}W(u)=\sum_{\lambda\in\Lambda(u)}b_{1\lambda}b_{2\lambda}.
\]
For $1\le v\le u$, put $\Delta=\Lambda(u)\setminus\Lambda(v)$.
Then
\begin{equation}\label{eq:growth}
 \sum_{\lambda\in\Delta}b_{1\lambda}b_{2\lambda}
 \le\cost(u)-\cost(v)
 \le\sum_{\lambda\in\Delta}\Lrank(T_\lambda).
\end{equation}
In particular there is a strict increase precisely when $\Delta$
is nonempty.
\end{theorem}

Here the direct sum separates the coordinates of all three legs.
The rank of this sum is a single optimization problem.
We use no general rank additivity assertion.

\begin{proof}
The word module on leg $i$ is the $N$th tensor power of
$\Q^{d_i}$, with $S_N$ permuting the factors. The rational Young
symmetrizer construction and Schur--Weyl decomposition
\cite[Chapter~III, Theorem~1.6, proof of Corollary~1.7,
Corollary~2.4 and Lemma~2.6]{Kraemer} give coordinates
\[
 \bigoplus_{\lambda\vdash N}\Q^{b_{i\lambda}}\otimes S^\lambda.
\]
Indeed the simple modules are defined over $\Q$ and remain simple
after extension to $\mathbb C$. The multiplicity space is the
image of the Young symmetrizer. Its rational matrix has the same
rank after extending scalars, so the complex dimension formula
\cite[Theorem~5.22.1]{Etingof} gives the stated multiplicity.
In particular $b_{i\lambda}>0$ just when the number of rows
$\ell(\lambda)$ is at most $d_i$. On the second leg dualize the
decomposition, using the word basis to identify that module with
its dual. The word actions are permutation matrices, so this
identification is equivariant.

Consider one copy of $S^\lambda$ on the left and one of
$(S^\nu)^*$ on the right. The change of coordinates intertwines
the simultaneous word permutations with the two actions, so
a rational invariant restricts here to an intertwiner
$S^\nu\to S^\lambda$. Conversely if every such restriction is
an intertwiner then the matrix is invariant. Schur's lemma
\cite[Chapter~I, Section~3]{Kraemer} gives
zero for unequal labels and a scalar identity for equal labels.
Apply the lemma over $\mathbb C$ and read the scalar from a rational
diagonal entry.
Thus the individual matrices
$E_{p,r}\otimes I_{f_\lambda}$ on the $\lambda$ block, extended
by zero elsewhere, are rational invariant witnesses of rank
$f_\lambda$ after undoing the coordinates.

To see which witnesses span $W(u)$, take an admissible $X$ over $K$.
Each projection $\varphi\circ X$ for a $\Q$-linear
$\varphi:K\to\Q$ commutes with the rational change of coordinates
and is invariant. For different labels every $\varphi$ kills
each entry. For equal labels every $\varphi$ kills the off-diagonal
entries and the differences of diagonal entries in that copy pair.
The functionals separate points of $K$, so the copy pairs over
$K$ are zero and scalar identities, respectively. A nonzero
coefficient in some projection forces the corresponding scalar
of $X$ to be nonzero. This copy pair gives an invertible
submatrix of size $f_\lambda$ in the new coordinates, forcing
$f_\lambda\le u$. In the other direction each indicated witness
of degree at most $u$ belongs to $W(u)$ by Lemma~\ref{lem:hull}.

The witnesses are independent by their disjoint supports. Collect
them as slices. The coefficient index is $(\lambda,p,r)$, and
the only nonzero entries on that slice are ones at row
$(\lambda,p,j)$ and column $(\lambda,r,j)$,
$1\le j\le f_\lambda$. This proves the two equalities by
Lemma~\ref{lem:slices}. In particular each individual
$\Lrank(T_\lambda)$ is a lower bound for $\cost(u)$ when
$\lambda\in\Lambda(u)$.

For \eqref{eq:growth}, take a minimum cover at $u$ and kill all
rows outside the old labels $\Lambda(v)$. The projected generators
remain pure or zero and cover the old space, so the image of
their span has dimension at least $\cost(v)$ by taking a basis
among the projections. The kernel contains all newly added
witnesses. This gives the lower bound. Adjoining separate covers
for the new labels to an old optimal cover gives the upper bound.
\end{proof}

\subsection{Locating the second increase}\label{sec:sharp-matrix}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:first}]
Suppose both alphabets have size at least two. We use two
low-degree facts for $N\ge9$. The degrees $1$ and $N-1$
have labels $(N)$ and $(N-1,1)$, respectively, together with
their conjugates \cite[Proposition~1(ii) and preceding
discussion]{OR}. The smallest two distinct nonlinear degrees
are $N-1$ and $D_N=N(N-3)/2$ by Rasala's theorem as recorded
in \cite[Lemma~3.1]{BNOT}. The two-row degree formula gives
$f_{(N-2,2)}=\binom N2-\binom N1=D_N$
\cite[Section~6.1]{Braun}.

The conjugates have $N$ and $N-1$ rows. Since
$\min(d_1,d_2)\le N-2$, neither can occur on both legs.
The row multiplicity is $n_i$. By the one-box Pieri rule
\cite[Chapter~III, Theorem~6.5]{Kraemer},
\[
 b_{i,(N)}+b_{i,(N-1,1)}
 = d_i\binom{N+d_i-2}{d_i-1}.
\]
For clarity, both multiplicities and the degrees used here can
also be read directly from the dimension formulas used below.
For $(N-j,j)$ with $j=1,2$, the product in \eqref{eq:tail}
gives $j!f_{(N-j,j)}=N-1$ for $j=1$ and $N(N-3)$ for $j=2$.
In the Weyl numerator write
$\Delta_d(\lambda)=\prod_{1\le i<k\le d}(\lambda_i-\lambda_k+k-i)$.
Splitting off $i=1$ gives
$\Delta_d((N))/\Delta_d(0)=\binom{N+d-1}{N}$.
For $d\ge2$ put $T=\Delta_{d-1}(0)\prod_{j=1}^{d-2}(N+j)$.
The same split gives numerators $(N+d-1)T$, $(N-1)(d-1)T$
and $NT$ for $(N)$, $(N-1,1)$ and $(N-1)$, respectively.
Adding the first two gives $d$ times the third. For $d=1$,
the two-row multiplicity vanishes.
Thus the standard multiplicity is $m_i$, and
Theorem~\ref{thm:schur} gives
$\dim W(u)=n_1n_2+\one_{u\ge h}m_1m_2$ for $1\le u<D_N$.

For the same range the indicators and, when $u\ge h$, the centered
overlaps in \eqref{eq:blocks} belong to $W(u)$.
Their independence follows from the injections and $h>0$.
By dimension they exhaust $W(u)$. Lemma~\ref{lem:hull} also gives
the corresponding containment of every admissible input over $K$.
We may now use the two optimal nested covers in
Section~\ref{sec:projection}, proving the two formulas and the
prefix assertion for $1\le u<D_N$. Both $(N-1,1)$ and $(N-2,2)$
occur on both legs, so \eqref{eq:growth} gives strict increases
at $h$ and $D_N$. In particular there is a rational invariant
of rank $D_N$ outside \eqref{eq:blocks}, given by a new witness.
For $N\ge9$ we have $D_N\ge N^2/3$. For fixed $\eps>0$,
eventually $N^\eps>3$, so $N^{2-\eps}<D_N$. Thus the same
order works for all $1\le u\le N^{2-\eps}$.
For binary alphabets $N<D_N$ and $m_1=m_2=h$, giving
\eqref{eq:binary} for every $N\ge9$.
\end{proof}

\subsection{Changing the leading coefficient}\label{sec:coefficient}

Theorem~\ref{thm:cost} fixes the threshold to be $N^s$.
At an integral exponent, multiplying it by a constant can affect
which degree is accessible.

\begin{theorem}\label{thm:coefficient}
Fix $d_1,d_2\ge2$, an integer $j\ge1$ and $c>0$. Set
\[
 r=\begin{cases}j-1 & c<1/j!,\\ j&c\ge1/j!.\end{cases}
\]
Then $\cost(cN^j)=N^{\omega_{\Q}(a_1,r,a_2)+o(1)}$.
For all sufficiently large $N$, if $c<1/j!$ both the rational
span and the cost agree with those at $N^{j-1}$. If $c\ge1/j!$
the cost strictly exceeds $\cost(N^{j-1})$.
\end{theorem}

The last assertion concerns finite costs. The two possible
exponents need not be distinguished to apply the theorem.

\begin{proof}
For $\lambda=(N-t,\nu)$, pad $\nu$ to $t$ rows by zeros.
The Frobenius formula \cite[(5.17.1)]{Etingof} for a shape
$\mu$ of size $n$, padded to $d$ rows, gives
\[
 f_\mu\prod_{i=1}^d l_i!=n!\prod_{i<k}(l_i-l_k),
 \qquad l_i=\mu_i+d-i .
\]
Use $d=t+1$ for $\lambda$ and $d=t$ for $\nu$. The first shifted
length in the former is $N$, cancelling $N!$, and all the remaining
shifted lengths coincide with those for $\nu$. We obtain
\begin{equation}\label{eq:tail}
 t! f_\lambda=f_\nu\prod_{i=1}^t(N-t+i-\nu_i).
\end{equation}
Each factor lies between $(N-2t)_+$ and $N$.
Here $1\le f_\nu\le t!$ by the hook formula
\cite[Theorem~5.17.1]{Etingof}, with the empty shape of degree one.
In particular $f_\lambda\le N^t$.

For sufficiently large $N$ and all partitions supported on both
legs we claim the exact test
\begin{equation}\label{eq:layer}
 f_\lambda\le cN^j
 \quad\Longleftrightarrow\quad
 t<j\quad\text{or}\quad(t=j\text{ and }f_\nu/j!\le c).
\end{equation}
For $t<j$ use $N^{j-1}\le cN^j$. For $t=j$, the upper bound in
\eqref{eq:tail} includes equality at $c=f_\nu/j!$.
The lower bound excludes every smaller $c$ eventually, since
$(1-2j/N)^j$ tends to one and $f_\nu$ takes only finitely many
integer values.

To exclude $t\ge k'=j+1$ uniformly, keep the first row of
length $w\ge N/d_1$ and remove bottom corner boxes until just
$k'$ boxes remain below it. By the branching rule
\cite[Theorem~9.2(ii)]{James}, each removal can only decrease
the degree. Apply \eqref{eq:tail} at size $w+k'$ to the remaining
shape. For $N\ge2d_1 k'$ this yields
\[
  k'! f_\lambda\ge(w-k')^{k'}
      \ge\big(N/(2d_1)\big)^{k'}.
\]
This proves \eqref{eq:layer}.

Every admitted label now has $t\le r$ and $f_\lambda\le N^r$.
By the proof of Theorem~\ref{thm:schur} we have
$W(cN^j)\subseteq W(N^r)$, hence $\cost(cN^j)\le\cost(N^r)$.
If $r=j-1$ the reverse inclusion holds eventually by monotonicity.
If $r=j$, the shape $(N-j,j)$ is admitted since $f_{(j)}=1$.
Its degree exceeds $N^{j-1}$ eventually by the same lower bound
with $k'=j$, so \eqref{eq:growth} gives strict increase.

For $r=j$ we still need a lower bound of the right order.
Put $B=2(j!+d_1+d_2)$, $q=\lfloor N/B\rfloor$, and take
$N\ge\max(B,4j)$. For $\lambda=(N-j,j)$, we have
$qj!\le N-2j$ and $qd_i\le N-2j$, so \eqref{eq:tail} gives
$f_\lambda\ge q^j$. In the Weyl dimension formula
\cite[Theorem~5.22.1]{Etingof},
\[
 b_{i\lambda}=\prod_{1\le p<k\le d_i}
          \frac{\lambda_p-\lambda_k+k-p}{k-p},
\]
each of the $a_i$ factors with $p=1$ is at least $q$ and all
others are at least one. Thus the single allowed block contains
$\MM(q^{a_1},q^j,q^{a_2})$ by restriction.
Since $N\le 2Bq$, increasing $q$ to $N$ increases its rank by at
most a fixed factor, the rank for width $2B$, by digit grouping
and padding. This gives the lower exponent by \eqref{eq:omega}.
The upper exponent, and both bounds for $r=j-1$, follow from
Theorem~\ref{thm:cost} and Corollary~\ref{cor:two} below.
\end{proof}

\section{A finite range for any number of legs}\label{sec:multi}

For this section assume
\[
 N\ge\max(9,2+\max_i d_i),\qquad h=N-1,\qquad D_N=N(N-3)/2 .
\]
The matrix result restricts each leg separately. Applying it again
to pairs of legs will leave just one possible tensor for each set
of centered tests.

Give each leg the following labels. An unmarked label specifies
a content $p$, with factor $c_p(x)$. A marked label specifies
$(p,a)\in\mathcal D_i$, with factor
\[
  g_{p,a,t}(x)=c_p(x)\big([x(t)=a]-p_a/N\big),\qquad 1\le t\le N.
\]
For a tuple $q$ of labels write $S(q)$ for its marked legs.
Let $B_q$ be the sum over $t$ of the products of these factors.
For no marks this gives $N$ times a block indicator. With one
mark the sum vanishes.

In the zero-sum space $U\subset\Q^N$ let
$v_t=e_t-\one/N$. Its first $h$ such vectors form a basis
and $v_N=-\sum_{t\le h}v_t$. Use the notation
\begin{equation}\label{eq:simplex}
 T_\ell^*=\sum_{t=1}^N v_t^{\otimes\ell},\qquad
 \beta_N=\alpha_{\Q}(T_3^*),\qquad
 \gamma_0=1,\quad\gamma_2=h,\quad\gamma_3=\beta_N,\quad
 \gamma_\ell=N\quad(\ell\ge4).
\end{equation}
The superscript distinguishes these tensors from the multiplication
tensors indexed by partitions.

\begin{theorem}\label{thm:multi}
We have $h\le\beta_N\le N$. For $1\le u<D_N$ the $B_q$ with
$|S(q)|\ne1$ and $\gamma_{|S(q)|}\le u$ form a basis of $W(u)$
and, over every characteristic-zero field, of the span of the
admissible inputs. In particular
\[
 \dim_\Q W(u)=
 \sum_{\substack{S\subseteq[k],\ |S|\ne1\\\gamma_{|S|}\le u}}
 \prod_{i\in S}m_i\prod_{i\notin S}n_i ,
\]
where $m_i$ is given by the same formula as in
Theorem~\ref{thm:first}. For $N\le u<D_N$, replacing every
$g_{p,a,t}$ by $c_p(x)[x(t)=a]$ gives another basis with the
same index set.
\end{theorem}

\subsection{Coordinates and their ranks}

In the basis $v_1,\ldots,v_h$ the coefficient of $T_\ell^*$ at
$(a_1,\ldots,a_\ell)$ for $\ell\ge1$ is
\[
 [a_1=\cdots=a_\ell]+(-1)^\ell.
\]
For $\ell\ge2$ flatten by separating one leg. Index the other
side by the $h$ constant tuples to get the minor
$I_h+(-1)^\ell\one\one\tr$. It is invertible in characteristic
zero since a kernel vector would be constant and
$1+(-1)^\ell h\ne0$. The rank of any flattening bounds
asymptotic rank from below by applying that flattening to powers.
The defining sum bounds rank by $N$, while for $\ell=2$ the
matrix has just $h$ rows. For $\ell\ge4$ separate two legs from
the others and take the constant tuples plus one nonconstant
tuple on each side. The resulting $N$-square minor has every
entry $(-1)^\ell$, plus one on the first $h$ diagonal entries.
Subtract the last row from the others to see that it is invertible.
This proves \eqref{eq:simplex} as a list of asymptotic ranks,
including the asserted bounds on $\beta_N$. For the cubic case,
extension of scalars preserves rational asymptotic rank
\cite[Section~7]{ITR}.

For an invariant $X$ with $\alpha_K(X)<D_N$, flatten one leg
against the others, treating the tuple of their letters as one letter.
This matrix is invariant and has rank below $D_N$. The singled-out
leg has at most $N-2$ letters, so Section~\ref{sec:sharp-matrix}
applies even when the product alphabet is much larger. Choose the
singled-out leg as the second leg of \eqref{eq:blocks}. Each
one-leg slice therefore lies in the span of the $c_p$ and
$g_{p,a,t}$ for $t\le h$. These vectors are independent by
Lemma~\ref{lem:coords}. Choose a left inverse on each leg.
Projecting each leg back to its span fixes $X$, so $X$ is in the
tensor product of these spans.

In these coordinates fix the labels $q$ and read their coefficients,
using the coordinate functionals for $c_p$ on unmarked legs and
sending $g_{p,a,t}$ to $v_t$ on marked legs, zero on the other
labels. This works for $t=N$ too, since the sum over $t$ vanishes.
The resulting tensor $Y$ on the $\ell=|S(q)|$ copies of $U$
is invariant under simultaneous permutations of the $N$ coordinates.
Indeed, permutation of positions acts on the $g$ vectors by the same
permutation of their position indices and preserves the content
indicators. The procedure consists of local maps and contractions,
so $\alpha_K(Y)\le\alpha_K(X)$. On $B_q$ it gives $T_\ell^*$,
and on every other $B_{q'}$ it gives zero. Conversely the maps
$v_t\mapsto g_{p,a,t}$ together with the prescribed unmarked
factors recover $B_q$ from $T_\ell^*$. Thus the nonzero $B_q$
are independent and have asymptotic ranks $\gamma_\ell$. For no
marks the scalar is $N$ and the same conclusions hold.

\subsection{A constraint on every pair of slots}\label{sec:contrast}

Take $Y$ as above with $\ell\ge1$ in ordinary coordinates on
$[N]^\ell$. For any two slots, keeping all others fixed, we claim
\begin{equation}\label{eq:contrast}
 Y_{ac}-Y_{bc}=Y_{ad}-Y_{bd}
 \qquad\text{if }\{a,b\}\cap\{c,d\}=\varnothing .
\end{equation}
We encode a position by a binary word with a single one. Pairing
two such words gives a word over four letters, so the matrix
result controls the mixed difference in \eqref{eq:contrast}.

Send each $e_t$ to the function $w\mapsto[w(t)=1]$ on binary words.
The local maps preserve simultaneous permutation invariance and
cannot increase asymptotic rank. Group the chosen slots into a
four-letter alphabet on one side of a matrix and all others on
the opposite side, using a dummy letter there if necessary.
Its rank is below $D_N$. Since $4\le N-2$, fixing the other
side gives a combination of content indicators and single-position
letter tests within each content by Section~\ref{sec:sharp-matrix}.

Use words with a single one in each slot to recover the entries of
$Y$. The four pairs in \eqref{eq:contrast} have the same joint
content. At each position at least one of the two bits stays zero
throughout the four pairs, by disjointness. Thus every letter test
has zero mixed difference, proving the claim.

Let $C$ denote the coordinates of $Y$ in the $v_1,\ldots,v_h$
basis, obtained by applying $e_a\tr-e_N\tr$ in each slot.
Changing an index $a$ to $b$ against a fixed index $c$ preserves
$C$ whenever both $a,b$ differ from $c$. Indeed the difference
uses \eqref{eq:contrast} with $d=N$.

For $\ell\ge2$ all nonconstant tuples therefore have a common
value $z$. Start with any two slots carrying different indices.
We can change their entries to any prescribed distinct $a,b$.
Move the first temporarily to one different from the current
second entry and from $b$, then set the second to $b$ and the
first to $a$. Keeping that pair, change each other entry to $b$
against $a$. If it starts at $a$, first move it to a third value
against $b$. We have reduced to a tuple with one $a$ and all
other entries $b$. To move the exceptional entry from slot $r$
to slot $s$, use the two-slot operation to change $(a,b)$ to
$(b,a)$ in slots $r,s$. The temporary third value needs no
extra slot.

Finally interchange $a$ and $N$ in all slots and evaluate $C$
at $\ell-1$ copies of $a$ and one $b\ne a$.
The $a$ contrasts change sign and the $b$ contrast becomes
the $b$ contrast minus the $a$ contrast. Invariance gives
\[
 z=(-1)^{\ell-1}\big(z-C(a,\ldots,a)\big).
\]
Thus $C$ is $(-1)^\ell z$ times the coordinates of $T_\ell^*$.
For $\ell=1$ the same interchange gives $C(b)=C(b)-C(a)$,
so $Y=0$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:multi}]
A nonzero component for $q$ recovers a scalar multiple of
$T_{|S(q)|}^*$, with the empty set handled by a scalar.
Its asymptotic rank cannot exceed $u$. Restoring the coordinates
shows that the input lies in the span of the indicated $B_q$.
Conversely each indicated $B_q$ is itself an invariant witness
over $\Q$ and over $K$. The rational span assertion follows from
Lemma~\ref{lem:hull}. Counting the choices of labels at each
fixed $S$ gives the dimension.

If $u\ge N$ within this range, all mark sets except singletons
are allowed. To pass to uncentered tests, change one leg at a
time. The difference is a scalar multiple of the term with that
leg unmarked and the same content. Applying this relation in both
directions proves equality of the spans for the lists with all
mark sets. Centered singleton terms vanish and uncentered ones are
multiples of the corresponding unmarked terms. Dropping them
preserves the spans. The number of remaining terms equals the
dimension, giving the second basis.
\end{proof}

The uncentered terms measure individual overlaps at a common
position. The empty mark set supplies the block indicators up to
the factor $N$. We leave $\beta_N$ unevaluated. A change of
span alone does not measure a change in the minimum number
of pure generators.

\subsection{Fixed contents and the first increase}\label{sec:block-window}

\begin{corollary}\label{cor:block-window}
On a fixed block $p$ take precisely the labels of
Theorem~\ref{thm:multi} whose contents equal $p$.
The restrictions of the corresponding $B_q$ form a basis of
the block sublevel span over each field and of its rational hull.
The dimension formula holds with each $n_i$ replaced by one and
each $m_i$ by the number of distinct letters present in $p_i$
minus one.
\end{corollary}
\begin{proof}
Extend by zero from the block. This preserves invariance and
asymptotic rank and commutes with rational linear projections.
Restrict the full expansion back to $p$. Terms belonging to other
contents vanish, and each retained basis member extends back to
itself. Hence its rank bound and independence on the block follow
from those on full words. Each marked label now has just the
present nonreference letters as choices, and an unmarked leg
has only one choice. Counting at fixed mark set proves the formula.
\end{proof}

\begin{proposition}\label{prop:first-multi}
Write $h=N-1$. For $1\le u<h$, the full cost is $L_N$ and each
block costs one. For $u\ge h$, the full cost exceeds $L_N$ if
$b\ge2$, and a block $p$ costs at least $h$ if there are distinct
legs $i,j$ such that $p_i$ and $p_j$ each contain at least two
distinct letters. Both lower bounds for $u\ge h$ hold as soon as
$N\ge4$, with arbitrary alphabet sizes subject to these conditions.
A block with no such pair of legs costs one at every length and
every $u\ge1$.
\end{proposition}
\begin{proof}
Below $h$ in the stated range of Theorem~\ref{thm:multi},
only terms without marks are available. On each block the nonzero
constants have rank one, and the indicators on full words are
independent. For the lower bounds, suppose just $h\ge3$.
If the contents allow two marks, choose a present nonreference
letter on each of those legs and leave the others unmarked.
The calculation for $T_2^*$ and the local injections require
only $h\ge3$. This witness has asymptotic rank $h$, also on
the block by zero extension. A cover must contain at least $h$
terms to span it. On full words the witness and all indicators
are independent by the same coordinate projections. Two active
alphabets permit such a choice of contents.
If the block permits at most one mark, the position permutations
are transitive on it since at most one word can vary.
\end{proof}

\subsection{A quantitative increase at the upper endpoint}\label{sec:endpoint}

\begin{proposition}\label{prop:endpoint}
The full cost is constant on $[N,D_N)$. For any set $\mathcal P$
of distinct unordered pairs of active legs, and $1\le u<D_N$,
\[
 \cost(D_N)-\cost(u)\ \ge\
 \sum_{\{i,j\}\in\mathcal P}
 \left(\prod_{r\notin\{i,j\}} n_r\right)
 \sum_{\substack{\lambda\vdash N\\ f_\lambda=D_N}}
 b_{i\lambda} b_{j\lambda}.
\]
In particular the cost strictly increases at $D_N$ if $b\ge2$.
\end{proposition}

\begin{proof}
Theorem~\ref{thm:multi} gives constancy by Lemma~\ref{lem:hull}.
On each leg take a rational projection onto the span of the
indicators and centered tests. Average its conjugates under
position permutations. This still maps into the same space and
fixes it pointwise, since the space is invariant.
The product $\pi$ of these local projections preserves invariance,
fixes $W(u)$, is idempotent and sends pure tensors to pure
tensors or zero.

For every pair in $\mathcal P$ take each identity witness
of degree $D_N$ from Theorem~\ref{thm:schur} on those two legs.
Multiply it by one content indicator on each remaining leg.
Call the resulting tensor $Y$. Both $Y$ and $\pi Y$ are rational
invariants of rank at most $D_N$. Thus $Y-\pi Y$ belongs to
$W(D_N)\cap\ker\pi$.

We show that these differences are independent. Fix a chosen
pair and contents for the remaining legs. Evaluate the remaining
legs at word representatives and average over simultaneous
permutations of the chosen pair. The result is an invariant
matrix. Read one specified diagonal entry of a degree-$D_N$
identity witness in Schur coordinates.

This functional vanishes on every projected tensor $\pi Y$.
Indeed its averaged matrix still lies in the product of the two
local spans. Any invariant matrix in that product lies in
\eqref{eq:blocks}. To check this, repeat the coordinate argument of
Section~\ref{sec:contrast} with at most two marked legs.
For exactly two, \eqref{eq:contrast} follows directly from
permutation invariance since all ordered pairs of distinct positions
lie in one orbit. The nonconstant coordinates and the diagonal
are then linked by the same interchange, without any rank
assumption. The resulting indicator and two-mark components lie
in the old matrix span, which has zero entries at degree $D_N$.

On an unprojected witness for the same pair, we obtain zero
if the other contents disagree and otherwise recover the chosen
matrix, so exactly one witness has reading one. For a different
pair, at least one of the tested legs enters only through its
content. This remains true after averaging. Invariance now implies
dependence only on both contents, since one may permute the other
word to any word of the same content. Thus this matrix also gives
zero. This proves independence.

The image under $\pi$ of the span of a minimum cover at $D_N$
covers $W(u)$ by pure tensors or zeros. A basis among these images
has at least $\cost(u)$ members. Adding the dimension lower bound
from the kernel gives the displayed inequality. Each active pair
supports the shape $(N-2,2)$, giving strict increase.
\end{proof}

\section{Rectangular matrix multiplication}\label{sec:rect}

Take nonnegative integers $a,b,c$. Put $a$ edges between
vertices $0$ and $1$, $b$ between $1$ and $2$, and $c$ between
$2$ and $0$.
Define $\omega_{\Q}(a,b,c)$ to be its $\tau$.
Grouping the three sets of digits, the coordinate of leg $0$ is
$(p,r)$, that of leg $1$ is $(p,j)$, and that of leg $2$ is
$(r,j)$. Thus its tensor at width $q$ is precisely
$\MM(q^a,q^b,q^c)$ after reindexing. In particular
\begin{equation}\label{eq:omega}
 \begin{aligned}
 \omega_{\Q}(a,b,c)&=\log_2\alpha_{\Q}(\MM(2^a,2^b,2^c)),\\
 \Lrank(\MM(q^a,q^b,q^c))&=q^{\omega_{\Q}(a,b,c)+o(1)}
       \qquad(q\to\infty)
 \end{aligned}
\end{equation}
by Lemma~\ref{lem:width}.

\begin{corollary}\label{cor:two}
For $k=2$, $s\ge0$ and $d_1,d_2\ge2$,
\[
 \Phi_{\dd}(s)=\omega_{\Q}(d_1-1,\lfloor s\rfloor,d_2-1).
\]
For $k=2$ and $s\ge0$, if at least one alphabet has size one, then
$\Phi_{\dd}(s)=A$.
\end{corollary}
\begin{proof}
Every permitted edge joins the two legs. With $r$ copies,
$G_H(q)$ is the identity of size $q^r$, so $\tau(H)=r$.
After augmentation the exponents are nondecreasing in $r$
by fixing extra digits to the dummy value. When $d_1,d_2\ge2$,
the maximum occurs at $r=\lfloor s\rfloor$. With a one-letter leg
the only graph is empty.
\end{proof}

\paragraph{Numerical application of an external result.}
We specify the input carefully because \cite[Theorem~1]{VW} is
stated for arithmetic exponents. We use the rank calculation in
\cite[Sections~4 and 4.1]{VW}, before the passage to arithmetic
complexity. At a fixed integer format the weights are the base-two
logarithms of the dimensions. For positive integral $a,b,c$ with
$ab<(a+b)c$ and the other two cyclic inequalities, its positive-arm
case over $\Q$ gives
\begin{equation}\label{eq:external}
 \log_2\alpha_{\Q}(\MM(2^a,2^b,2^c))
    =\frac{(ab+ac+bc)^2}{4abc}.
\end{equation}
The calculation below takes just this positive-arm case as
its external input. In Section~\ref{sec:integral} we use a more
general spectral result that also covers the other ranges.

Take $d_1=d_2=2$ and $r=\lfloor s\rfloor$.
For $r=0$ the exponent is $2$ directly. For $r\ge1$ the triple
$(1,r,1)$ satisfies all three strict inequalities. By
Corollary~\ref{cor:two}, \eqref{eq:omega} and \eqref{eq:external},
\[
 \Phi_{(2,2)}(s)=\frac{(2r+1)^2}{4r}
                =1+r+\frac{1}{4r}.
\]
This is the specialization of \cite[Corollary~2]{VW}.
It gives $9/4$ at $s=1$ and $25/8$ at $s=2$.
In particular, the exponent of $\cost(N)$ is the square
multiplication exponent by Corollary~\ref{cor:two}, and the
external value gives $\cost(N)\le N^{5/2}<N^3$ eventually by
taking $\eps=1/4$ in Theorem~\ref{thm:cost}.
The recovery formula \eqref{eq:binary} is independent of this
evaluation.

\section{From integer thresholds to one triangle}\label{sec:integral}

We now return to arbitrary $k$. If $b<2$, each block is a
single orbit. Indeed the only word that can vary on that block can
be taken to any other word of its content by permuting positions.
The block indicators are independent and pure, so $\cost(u)=L_N$
for every $u\ge1$. Only the empty graph is allowed. Its augmentation
is a star with exponent $A$ by flattening at the center.
For $b=2$ all edges join the same two active vertices. Their number
is their exponent, so $\Phi_{\dd}(s)=\Phi_{\dd}(\lfloor s\rfloor)$,
even with additional one-letter alphabets. We assume $b\ge2$ below.

\subsection{An extremizer without weighted estimates}

Write $D_r^{\rm all}$ for $r$ copies of the single edge $\act$.
On the active legs its width-$q$ tensor is diagonal of size $q^r$.
The augmented tensor has the index pattern of the Kruskal operator
\cite[Section~3.5]{AKK}. One label in $[q^r]$ occurs in every input,
and the output groups the $b$ indices in $[q^{a_i}]$ into one leg.
We study rank with this grouping.

\begin{lemma}\label{lem:full-edge}
At every integer $r\ge0$,
$\Phi_{\dd}(r)=\tau((D_r^{\rm all})^+)$. At a real $s\ge0$ the
values for $\lfloor s\rfloor$ and $\lceil s\rceil$ bound
$\Phi_{\dd}(s)$ from below and above.
\end{lemma}
\begin{proof}
The diagonal has ordinary and asymptotic ranks $q^r$ by its defining
sum and a one-leg flattening, so the graph is eligible at $r$.
Let $H\in\HH_r$ and fix $\eta>0$. For large $q$,
Lemma~\ref{lem:width} gives a rational decomposition of $G_H(q)$
into at most $q^{r+\eta}$ pure terms. Divide it into
$L=\lceil q^\eta\rceil$ lists of size $q^r$, padding by zeros.
Each list sums to a local linear image of the diagonal. Send each
diagonal basis vector to the corresponding factor of the summand.
On inactive legs keep the dummy coordinate, absorbing all scalar
factors into one active leg. Tensor these maps with identities on the
added digits and leave the center fixed. Subadditivity gives
\[
  \Lrank(G_{H^+}(q))\le L\,\Lrank(G_{(D_r^{\rm all})^+}(q)).
\]
For large $q$ we have $L\le q^{2\eta}$. Applying
Lemma~\ref{lem:width} once more bounds the exponent on the left by
$\tau((D_r^{\rm all})^+)+3\eta$. Let $\eta$ tend to zero and use
monotonicity for the last assertion.
\end{proof}

This argument identifies a maximizer of the exponent. The
constant-factor comparison in Theorem~\ref{thm:cost} still uses
the full list of ordinary ranks.

\subsection{The spectral input}\label{sec:spectral}

We record the external results we need over $\Q$. On a finite vertex
set $V$ with $|V|\ge2$, a spectral point is a nonnegative real
functional on rational tensors, normalized on diagonal tensors,
additive for direct sums, multiplicative for tensor products and
monotone under local linear maps. The asymptotic rank is the
maximum of the evaluations, and the evaluations form a compact
family in the pointwise topology
\cite[Definition~2.14 and Theorem~2.15]{Zhou}.
A point assigns a logarithmic price $\sprice(S)$ to a shared
binary label on each nonempty $S\subseteq V$. Put
$\sprice(\varnothing)=0$ by convention.
We use base-two logarithms for spectral prices and rank exponents. We use the set of all
such profiles. Write $\sprice_{ij}=\sprice(\{i,j\})$. The following
facts use the notation of Zhou \cite{Zhou}.

\begin{enumerate}
\item Prices lie in $[0,1]$, vanish on singletons and equal one on
$V$. The rank exponent of nonnegative hyperedge weights is the
maximum of their price sum, with each price multiplied by its
weight. In particular
$\tau(H)=\max_{\sprice}\sum_{e\in E(H)}\sprice(e)$, with repeated
occurrences counted separately \cite[Definition~2.30 and
Lemmas~2.29, 2.31 and 3.1]{Zhou}. Our dummy coordinates only
embed the incident slots by zero extension. Selecting those slots
back gives the inverse restriction on the support.
\item On subsets of $U\subset V$ with $|U|\ge2$, the profile is
$\sprice(U)$ times a profile on $U$, also at scale zero
\cite[Lemma~2.32]{Zhou}. A surjection $g:V\to V'$ pulls a profile
$\sigma$ back to $S\mapsto\sigma(g(S))$ by grouping legs
\cite[Lemma~3.5 and its proof]{Zhou}. The full set still has price
one. Thus a normalized profile on $U$ can also be used on $V$ by
any retraction onto $U$.
\item For nonnegative masses $v_i$, the copositivity constraint is
\begin{equation}\label{eq:copos}
 4\sum_{i<j}v_i v_j\sprice_{ij}\le\Big(\sum_i v_i\Big)^2
\end{equation}
\cite[Lemma~3.2]{Zhou}. We also use a lower bound for nonnegative
pair weights $W_{ij}$. The price $\sum_{i<j}W_{ij}\sprice_{ij}$ is at
least the minimum weight of a nontrivial cut
\cite[Lemma~2.27 and Proposition~2.33(2)]{Zhou}. We use the cut
bound only for ordinary graphs.
\item On three vertices let $\Psi(x,y,z)$ be the maximum of
$x\sprice_{12}+y\sprice_{13}+z\sprice_{23}$. This is symmetric in
$x,y,z$. For $0\le z\le\min(x,y)$,
\begin{equation}\label{eq:gain}
 \Psi(x,y,z)=x+y+\gain(x,y,z),\qquad
 \gain(x,y,z)=
 \begin{cases}
 ((x+y)z-xy)_+^2/(4xyz) & z>0,\\
 0 & z=0 ,
 \end{cases}
\end{equation}
where $w_+=\max(w,0)$. This is \cite[Definition~4.16 and
Lemma~4.17]{Zhou}, using the rectangular formula of \cite{VW}.
A triple of weight $f$ adds exactly $f$ on these three vertices.
\end{enumerate}

For supports of size at least two, a weight $w$ represents $\lfloor Lw\rfloor$ independent
bits at scale $L$. We may first sum all weights on each support,
which leaves the price sum unchanged. The logarithm of the ordinary rank divided by
$L$ tends to the stated maximum. Indeed the asymptotic rank lower
bound loses at most one unit per support before division by $L$.
For the upper bound, with positive integers $L,M$, take
$\lfloor L/M\rfloor+1$ copies of the integer graph with
multiplicities $\lceil Mw\rceil$. Fixing surplus bits recovers the desired
tensor. First let $L$ tend to infinity with $M$ fixed, and then
let $M$ tend to infinity, using the uniform price bound.
For integer weights each bit at scale one is a separate edge.
The three pair sums in \eqref{eq:omega} therefore give
$\omega_{\Q}(a,r,c)=\Psi(a,c,r)$.

\subsection{Optimizing the shared edge}

\begin{proposition}\label{prop:weighted}
On the augmented vertex set, for every $t\ge0$,
\[
 \max_{\sprice}\left(\sum_i a_i\sprice_{0i}
                   +t\sprice(\act)\right)=\Psi(m,R,t)=\kap(t).
\]
\end{proposition}
\begin{proof}
Fix a profile and put $V=\sum_i a_i\sprice_{0i}$,
$\lambda=\sprice(\act)$. On the active vertices use the pair weights
$a_i a_j$. Every nontrivial cut has value $v(A-v)$, where $v$
and $A-v$ are at least $m$. Hence its value is at least $C$ by
$(v-m)(A-v-m)\ge0$. Isolating a lightest vertex leaves a
nonempty complement of mass $R$, so that cut attains $mR=C$.
Apply the cut bound on $\act$ and scale the restricted profile by
$\lambda$. This gives
$\sum_{i<j}a_i a_j\sprice_{ij}\ge C\lambda$,
including the case $\lambda=0$. Now put mass $x>0$ on the center
and mass $a_i$ on leaf $i$. By \eqref{eq:copos},
\[
 4xV+4C\lambda\le(A+x)^2,\qquad
 V+t\lambda\le\frac{(A+x)^2}{4x}+(t-C/x)\lambda .
\]
For $At\le C$ take $x=A$ and use $\lambda\ge0$. In the middle
range of \eqref{eq:envelope} take $x=C/t$, cancelling the second
term. For $(R-m)t\ge C$ we have $R>m$. Take $x=R-m$ and use
$\lambda\le1$, obtaining $R+t$. These three bounds give $\kap(t)$.

For the reverse bound group into the center, a lightest leaf,
and all remaining leaves. Pulling back a maximizing profile for
the triangle gives precisely $\Psi(m,R,t)$. This is the three-part
bound of \cite[Proposition~5.15]{Zhou} with the shared edge meeting
the last two parts. For $t\le m$, \eqref{eq:gain} adds
$(At-C)_+^2/(4Ct)$ to $A$, with zero increment for $t=0$.
For $t\ge m$ it adds $(C-(R-m)t)_+^2/(4Ct)$ to $R+t$.
Expanding the squares gives \eqref{eq:envelope} in both cases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:integer}]
For an eligible graph $H$, its original edges have total price
at most $\lambda\tau(H)$ under any augmented profile. Indeed,
use restriction to $\act$ and extend the normalized profile back
to the original vertices by a retraction. Thus
$\tau(H^+)\le\kap(s)$ by Proposition~\ref{prop:weighted}.
For $r$ copies of the full active edge we attain $\kap(r)$, which
equals $\omega_{\Q}(m,r,R)$ by \eqref{eq:omega}. Rounding down
gives the asserted lower bound. The two-leg case was proved at
the start of this section.

For $s>0$ the first and last expressions in \eqref{eq:envelope}
are strictly below $A+s$. In the middle range,
$0<As-C<2ms$, so
$\kap(s)-A=(As-C)^2/(4Cs)<s$ since $m^2\le C$.
\end{proof}

For a general criterion for equality with total weight, see
\cite[Theorem~5.10]{Zhou}. The quantitative bound above determines
how much can be saved at integer thresholds.

\section{Jumps between consecutive integers}\label{sec:fraction}

Write $F(s)=\Phi_{\dd}(s)$. For $0\le a<c$, all the candidates on
$[a,c]$ lie in the finite list $\HH_c$ and a candidate enters at
its input exponent. Thus $F$ is nondecreasing, locally constant to
the right, and right-continuous. A jump at $s>0$ is equivalently a
strict gap between $F(s)$ and a common upper bound for all preceding
values. If $F(a)<F(c)$, minimize the input exponent among candidates
in $\HH_c$ with augmented exponent exceeding $F(a)$. This gives a
jump in $(a,c]$.

\subsection{A family on three leaves}

Assume $b\ge3$. Choose a lightest leaf $i$ and two further active
leaves $j,k$. For arbitrary nonnegative integers $x,y,z,f$,
let $H$ have multiplicities $x,y,z$ on $ij,ik,jk$, respectively,
and $f$ copies of the triple $ijk$, with no other edges. Then
\begin{equation}\label{eq:tri-test}
 \tau(H)=f+\Psi(x,y,z),\qquad
 \tau(H^+)\ge f+\Psi(x+p,y+q,z),
 \quad p=a_j,\quad q=R-p .
\end{equation}
For the equality restrict to the three leaves, bounding the scale
by one, and extend a maximizing profile by a retraction. For the
inequality group the vertices into $\{0,i\}$, $\{j\}$, and all
remaining leaves. The spoke to $i$ becomes a singleton, the other
spokes add $p$ and $q$, and each triple still meets all three parts.
Pulling back a maximizing triangle profile gives the bound for this
particular $H^+$ before taking any maximum over graphs.

When $b=3$, every permitted graph has this edge description. For the input equality
in \eqref{eq:tri-test}, we may label the leaves without requiring $i$ to be lightest. Relabel so that
$x\ge y\ge z$ by choosing the common endpoint of the two largest
pairs first. The input exponent is then
\begin{equation}\label{eq:budget}
 B+\gain(x,y,z),\qquad B=x+y+f .
\end{equation}
If $z=0$, this is an integer, so such a candidate cannot improve on
$F(\lfloor s\rfloor)$ at $s$. For $z\ge1$ we will use the fact that
one copy of each pair on the three leaves and center costs at most
four in any profile, by \eqref{eq:copos} with four unit masses.

\begin{proposition}\label{prop:binary}
Suppose there are exactly three active alphabets, all binary.
The first six intervals of constancy are
\[
\begin{array}{c|cccccc}
s &[0,1)&[1,2)&[2,3)&[3,4)&[4,9/2)&[9/2,5)\\ \hline
F(s)&3&25/8&4&5&6&49/8 .
\end{array}
\]
For every integer $n\ge4$ there is a jump in $(n,n+1/2]$.
\end{proposition}
\begin{proof}
By \eqref{eq:envelope}, $F(0)=3$, $F(1)=25/8$, and $F(n)=n+2$
for integers $n\ge2$. If $z=1$, remove one copy of each of the six
pairs and bound all remaining prices by one. The augmented exponent
is at most $4+(x-1)+(y-1)+f=B+2$. Since $2\le B\le\lfloor s\rfloor$,
this cannot improve on the integer value either.

For $z\ge2$ and $s<5$, \eqref{eq:budget} forces
$x=y=z=2$ and $f=0$. The input exponent is $9/2$.
With mass $1/2$ at the center and one on each leaf,
\eqref{eq:copos} bounds the three spokes and the doubled triangle
together by $2(3+1/2)^2/4=49/8$. Grouping as in
\eqref{eq:tri-test} attains $\Psi(3,3,2)=49/8$.
Finally add $f=n-4$ triples to the doubled triangle.
Then $F(n+1/2)\ge n+2+1/8>F(n)$, giving a jump in the claimed
interval.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.48cm,y=1.18cm, font=\small]
 \draw[->] (-.18,2.65)--(5.38,2.65) node[right] {$s$};
 \draw[->] (-.10,2.55)--(-.10,6.78) node[above] {$F(s)$};
 \foreach \x in {0,1,...,5}
   \draw (\x,2.65)--++(0,-.09) node[below] {\x};
 \foreach \y in {3,...,6}{
   \draw[gray!35] (0,\y)--(5,\y);
   \node[left] at (-.12,\y) {\y};}
 \foreach \a/\b/\y in {0/1/3,1/2/3.125,2/3/4,3/4/5,4/4.5/6,4.5/5/6.125}{
   \draw[ink,very thick] (\a,\y)--(\b,\y);
   \fill[ink] (\a,\y) circle (1.58pt);
   \draw[ink,fill=white] (\b,\y) circle (1.58pt);}
 \node[above] at (1.46,3.15) {$25/8$};
 \draw[dashed,ink!70] (4.5,2.65)--(4.5,5.9);
 \node[below] at (4.5,2.55) {$\frac92$};
 \begin{scope}[shift={(6.15,3.55)},x=3.35cm,y=12cm]
  \draw[gray!65] (-.05,-.04) rectangle (1.05,.18);
  \draw[ink,very thick] (0,0)--(.5,0) (.5,.125)--(1,.125);
  \foreach \x/\y in {0/0,.5/.125}
   \fill[ink] (\x,\y) circle (1.58pt);
  \foreach \x/\y in {.5/0,1/.125}
   \draw[ink,fill=white] (\x,\y) circle (1.58pt);
  \node[left] at (-.05,0) {$6$};
  \node[left] at (-.05,.125) {$49/8$};
  \node[below] at (0,-.04) {$4$};
  \node[below] at (.5,-.04) {$9/2$};
  \node[below] at (1,-.04) {$5$};
 \end{scope}
\end{tikzpicture}
\caption{Three binary alphabets. The enlargement of $[4,5)$ shows
where the doubled triangle first beats the integer extremizer.
Filled circles include equality.}\label{fig:first}
\end{figure}

\subsection{How many jumps must there be?}

\begin{proposition}\label{prop:many}
Suppose $b\ge3$ and $n\ge\max(10,2m)$ is an integer.
For $0\le\theta\le1$,
\begin{equation}\label{eq:many}
 \left(\sqrt\theta-\frac{R+3}{\sqrt n}\right)_+^2
 \le F(n+\theta)-n-R\le\theta .
\end{equation}
The number of jumps in $(n,n+1)$ is at least
$\lceil\sqrt n/(2(R+3))\rceil-1$.
\end{proposition}
\begin{proof}
Since $R\ge2m$, for $s\ge2m$ we have $(R-m)s\ge C$.
The upper bound follows from Theorem~\ref{thm:integer}.
For the lower bound set $t=\lfloor n/2\rfloor$,
$f=n-2t$, and use \eqref{eq:tri-test} with $x=y=t$.
Choose the largest integer $z\le t$ such that
$\gain(t,t,z)\le\theta$. We have
\[
 \sqrt{\gain(t,t,z)}=(z-t/2)_+/\sqrt z\quad(z>0).
\]
Thus $\lfloor t/2\rfloor\le z<t$ since $\gain(t,t,t)=t/4>1$.
In particular $z\ge1$ and $n\le8z$. Our graph qualifies, giving
$F(n+\theta)\ge n+R+\gain(t+p,t+q,z)$.

For $x,y,z>0$ with $z\le\min(x,y)$, we have
$\sqrt{\gain(x,y,z)}\ge(z-(x+y)/4)/\sqrt z$. Indeed, when the
right side is positive, use $2\sqrt{xy}\le x+y$ and
$xy\le(x+y)^2/4$ in \eqref{eq:gain}. Maximality of $z$ yields
\[
 \sqrt\theta<\sqrt{\gain(t,t,z+1)}
 \le\sqrt{\gain(t+p,t+q,z)}+\frac{1+R/4}{\sqrt z}.
\]
Here the numerator $z+1-t/2$ is positive and we have replaced
$\sqrt{z+1}$ by $\sqrt z$. Since $\sqrt n\le3\sqrt z$, the last
term is at most $(R+3)/\sqrt n$. This proves \eqref{eq:many}.

Put $\delta=2(R+3)/\sqrt n$. Equation~\eqref{eq:many} bounds
$n+\theta+R-F(n+\theta)$ between $0$ and $\delta$. If
$J=\lceil1/\delta\rceil-1$ is positive, choose
$\delta<d<1/J$. The values at $n+jd$, $0\le j\le J$, strictly
increase. Each interval $(n+jd,n+(j+1)d]$, $0\le j<J$, therefore
contains a jump, and all lie inside $(n,n+1)$.
\end{proof}

For large $n$, the count is at least $\sqrt n/(4(R+3))$.
Taking $n=\lfloor s\rfloor$ also gives
$0\le s+R-F(s)\le3(R+3)/\sqrt s$ for all sufficiently large real $s$.

\subsection{The matching loss for three active alphabets}

\begin{proposition}\label{prop:sharp}
Suppose $b=3$ and $n\ge\max(10,3m)$ is an integer.
For $0\le\theta<1$,
\begin{equation}\label{eq:sharp}
 F(n+\theta)-n-R
 \le\left(\sqrt\theta-\frac1{4\sqrt n}\right)_+^2 .
\end{equation}
\end{proposition}
\begin{proof}
Use \eqref{eq:budget} for a maximizing graph. Then $B\le n$
by integrality. If $z=0$, its augmented exponent is at most
$F(n)=n+R$. Otherwise put
\[
 X=x-1,\quad Y=y-1,\quad Z=z-1,\qquad
 G=\gain(x,y,z),\quad G'=\gain(X,Y,Z).
\]
Remove one copy of each pair on the center and the three leaves.
This costs at most four. The residual leaf graph has exponent
$u=B-2+G'$ and hence price at most $u\sprice(\act)$.
The remaining spokes have total weight $A-3$.

If $m=1$, bounding every price by one gives an upper bound
$4+A-3+u=R+2+u$, where we bound the leaf part by $u$.
If $m>1$ and $u\le 2(m-1)$, the same price bound gives
$4+(A-3)+u\le R+3m-1\le R+n$.
In the remaining case the residual spokes have parameters
$m-1,R-2$, with $R-2\ge2(m-1)$. Apply
Proposition~\ref{prop:weighted} to the residual star at weight
$u>2(m-1)$, obtaining $R-2+u$ before restoring the six pairs.
Thus
\begin{equation}\label{eq:decrement}
 F(n+\theta)\le R+\max(n,B+G').
\end{equation}

We claim that
\[
 \sqrt{G'}\le\left(\sqrt G-\frac1{4\sqrt{x+y}}\right)_+ .
\]
Assume $G'>0$, so $Z>0$ and $XY<(X+Y)Z$. Put
$c=(X-Z)(Y-Z)=(x-z)(y-z)\ge0$. Since
$(x+y)z-xy=Z^2-c+2Z+1>0$, we can use
\[
 2\sqrt{G'}=\frac{Z\sqrt Z}{\sqrt{XY}}-\frac{c}{\sqrt{XYZ}},
 \qquad
 2\sqrt G=\frac{z\sqrt z}{\sqrt{xy}}-\frac{c}{\sqrt{xyz}} .
\]
Both $Z/X\le z/x$ and $Z/Y\le z/y$, and the subtracted term
decreases. Consequently
\[
 2(\sqrt G-\sqrt{G'})
 \ge(\sqrt z-\sqrt Z)\frac{z}{\sqrt{xy}}
 \ge\frac{\sqrt z}{2\sqrt{xy}}\ge\frac1{2\sqrt{x+y}} .
\]
This proves the claim, including $G'=0$ by the positive part.

Write $e=1/(4\sqrt n)$ and $T(v)=(\sqrt v-e)_+^2$ for $v\ge0$.
Since $x+y\le B\le n$, we have $G'\le T(G)$.
Both $T(v)$ and $v-T(v)$ are nondecreasing, as seen on either
side of $e^2$. From $G\le n-B+\theta$ we obtain
$B+G'\le B+T(n-B+\theta)\le n+T(\theta)$.
Equation~\eqref{eq:decrement} now gives \eqref{eq:sharp}.
\end{proof}

For fixed $0<\theta<1$ and sufficiently large $n$, the deficit
is at least $\sqrt\theta/(2\sqrt n)-1/(16n)
\ge\sqrt\theta/(4\sqrt n)$.
By \eqref{eq:many} it is at most $2(R+3)/\sqrt n$.
Finally, define the initial length to be the supremum of all
$\ell\ge0$ on which $F$ is constant on $[n,n+\ell]$.
Equation~\eqref{eq:sharp} gives constancy up to $\theta=1/(16n)$
inclusive. By \eqref{eq:many} there is a strict improvement for
$(R+3)^2/n<\theta\le1$. Thus for large $n$ the length lies
between $1/(16n)$ and $(R+3)^2/n$. Together with
Propositions~\ref{prop:binary} and \ref{prop:many}, this completes
the proof of Theorem~\ref{thm:fractional}.

\section{Exact thresholds and jump counts for three active alphabets}
\label{sec:three}
Section~\ref{sec:fraction} gives a jump bound for any $b\ge3$.
With three active alphabets we can optimize over the assignments
of the three pair multiplicities explicitly. The resulting formula
determines the first plateau and lets us count the jumps that follow.

\subsection{A finite maximum at every threshold}\label{sec:three-exact}
Suppose $b=3$ throughout this section. Order the three positive
values of $a_i$ as $m\le q\le p$, so $R=p+q$. Here $q$ denotes a
spoke multiplicity. Put $c=\sqrt{pq}$. Recall $F=\Phi_{\dd}$ and
the gain in \eqref{eq:gain}.

\begin{theorem}\label{thm:three-exact}
For $s\ge0$ put $n=\lfloor s\rfloor$ and
\[
 \mathcal C_s=\{(x,y,z)\in\mathbb Z_{\ge0}^3:
 x\ge y\ge z,\ x+y+g(x,y,z)\le s\}.
\]
Then
\[
 F(s)=\max\left\{\kap(n),\
 R+\max_{\mathcal C_s}
    \big(\lfloor s-g(x,y,z)\rfloor+g(x+p,y+q,z)\big)\right\}.
\]
In particular all values and jump locations are rational.
\end{theorem}

\begin{proof}
Write $x\ge y\ge z$ for the three pair multiplicities on the
leaves, $f$ for the triple multiplicity, $S=x+y$ and $B=S+f$.
We claim that maximizing the augmented exponent over the assignments
of these multiplicities gives
\begin{equation}\label{eq:best-assignment}
 \max\{\kap(B),B+R+g(x+p,y+q,z)\}.
\end{equation}
Label the leaves $i,j,k$ with spoke weights $m,p,q$ in that order
and assign $x,y,z$ to $ij,ik,jk$. Grouping $j,k$ gives the first
lower bound. Grouping $0,i$ gives the second, by \eqref{eq:tri-test}.

First consider just the pair weights, allowing nonnegative real
weights. By \cite[Corollary~6(i)]{WCLG}, the exponent on these four
vertices is the maximum over groupings into three classes. A grouping
into fewer classes is dominated by a refinement into three classes.
When the center is merged with one leaf, the sums of the largest
one, two and three resulting weights are at most $x+p$, $S+R$ and
$S+R+z$, respectively. Thus the triangle exponent is at most
$\Psi(x+p,y+q,z)$. Indeed, sort any nonnegative price vector in
decreasing order to increase the scalar product with decreasing
weights, and use the partial sums and the symmetry of $\Psi$.
Merging two leaves instead gives weights $a,A-a,w$ with
$m\le a\le R$ and $w\le S$. Convexity, symmetry and monotonicity
give $\Psi(a,A-a,w)\le\kap(S)$.

For $S\ge2m$ we have $\kap(S)=R+S$, so adding at most $f$ for
the triples proves the upper bound in \eqref{eq:best-assignment}.
If $S<2m$, put $d=\min(f,2m-S)/2$. Remove triple weight $2d$
and add weight $d$ to each leaf pair. This cannot decrease the
price under any profile, since the unit triangle has minimum cut
two and we may normalize on the leaves. The new weights satisfy
$S'=S+2d\le2m$, $B'=B$ and $z'\le y'\le m$. Hence
\[
 (x'+p)(y'+q)-y'(S'+R)=pq+q(x'-y')-(y')^2\ge0.
\]
The shifted gain is zero. If $S'=2m$ the preceding case gives
the bound $B+R$. Otherwise no triple remains and the pair bound
is $\kap(B)$. This proves the claim.

The input exponent is $B+g(x,y,z)$ for every assignment. For
integer weights and fixed eligible $(x,y,z)$, the largest permitted
$B$ is $\lfloor s-g(x,y,z)\rfloor$. The first term in
\eqref{eq:best-assignment} is at most $\kap(n)$, attained using
only $n$ triples. This proves the formula. On any bounded interval
only finitely many triples of integers occur, each with rational
gain, proving the last assertion.
\end{proof}

\subsection{The initial plateau and the leading term}\label{sec:three-leading}
\begin{theorem}\label{thm:three-leading}
For all sufficiently large integers $n$, uniformly for $0\le t<1$,
\[
 H_n(t)\coloneqq\sqrt{F(n+t^2)-n-R}
     =(t-c/\sqrt n)_++O_{\dd}(n^{-1}).
\]
The length of the initial constant interval is
$pq/n+O_{\dd}(n^{-3/2})$. For each fixed $0<u<v<1$ there are
$\Omega_{\dd,u,v}(n)$ jumps in $(n+u,n+v)$.
\end{theorem}

\begin{proof}
Take $n\ge2m$, so $F(n)=n+R$. Retain $B,S$ from the preceding
proof. We now work with square roots of gains, with the prime
denoting the shift $(x,y)\mapsto(x+p,y+q)$. Put
$G=\sqrt{g(x,y,z)}$ and $G'=\sqrt{g(x+p,y+q,z)}$.
Increasing either long edge weakly decreases the gain. Indeed the
numerator $(x+y)z-xy$ decreases weakly while $xyz$ increases, and
the case $z=0$ is immediate. When $G>0$, put
\[
 u_0=\sqrt{xy/z},\quad E=\frac{p y^2+q x^2+pqS}{2xy},\quad
 D=\sqrt{(1+p/x)(1+q/y)} .
\]
Writing $V$ for the signed expression before taking the positive
part in $G'$, direct substitution gives
\begin{equation}\label{eq:shift-identity}
 S=u_0^2+2G u_0,\quad D^2=1+(R+2E)/S,\quad
 SDV=(S+R)G-Eu_0 .
\end{equation}
The lower bound $E\ge c$ follows from
$2(E-c)xy=(\sqrt p\,y-\sqrt q\,x)^2+pqS$.

Suppose $H_n(t)>0$. Take any eligible multiplicities
$x\ge y\ge z$ and $f$ for which \eqref{eq:best-assignment}
attains $F(n+t^2)$. Its second term must attain this value.
With $k=n-B$ we have $G^2\le k+t^2$ and $G'^2=k+H_n(t)^2>k$.
In particular $z>0$, $G>0$ and $V=G'$.

Let $D_q,E_q,G'_q$ denote the quantities obtained by replacing
$p$ by $q$. Then $G'\le G'_q$. Positivity of $G'_q$ implies
$y>q$ by $(x+q)(y+q)<y(S+2q)$. Thus $1+2q/S\le D_q\le2$,
$E_q\ge q$ and $u_0\ge\sqrt{S/2}$. Applying
\eqref{eq:shift-identity} with these equal increments gives
$G-G'\ge G-G'_q\ge q/(2\sqrt{2S})$.

Here $H_n(t)\le t$. We use $\sqrt{k+1}\,s\le\sqrt{k+s^2}$
for $s=t,H_n(t)$ and rationalize the difference to obtain
\[
 G-G'\le\sqrt{k+t^2}-\sqrt{k+H_n(t)^2}
      \le\frac{t-H_n(t)}{\sqrt{k+1}} .
\]
If $t-H_n(t)\le2c/\sqrt n$, the coarse bound gives
$S\gg_{\dd}n$ and $k=O_{\dd}(1)$. In \eqref{eq:shift-identity}
now use $E\ge c$, $D\ge1$ and
$u_0=\sqrt{S+G^2}-G=\sqrt S+O_{\dd}(1)$.
It follows that $G'\le G-c/\sqrt S+O_{\dd}(1/S)$.
Thus $H_n(t)\le t-c/\sqrt n+O_{\dd}(1/n)$ whenever $H_n(t)>0$,
including the case $t-H_n(t)>2c/\sqrt n$.

For the lower estimate let $\alpha=\sqrt p/(\sqrt p+\sqrt q)$,
$x_0=\lfloor\alpha n\rfloor$ and $y_0=n-x_0$. Fix a positive
constant $K$ to be chosen below. For integers
$0\le j\le J=\lceil K\sqrt n\rceil$, set
\[
 x_j=x_0-pj,\qquad y_j=y_0+qj,\qquad
 S_j=x_j+y_j,\qquad f_j=n-S_j\ge0 .
\]
For large $n$ both long edges are positive throughout this range.
We need no ordering between them.
The largest real short edge with gain at most $t^2$ is
\[
 Z_j=\frac{x_j y_j}{S_j}
       \left(\sqrt{1+t^2/S_j}+t/\sqrt{S_j}\right)^2 .
\]
Write $\rho(S,t)$ for the squared factor in this expression.
For $n/2\le S\le T\le n$ we have
\[
 0\le\rho(S,t)-\rho(T,t)\ll (T-S)n^{-3/2},\quad
 0\le\rho(S,t)/S-\rho(T,t)/T\ll (T-S)n^{-2}.
\]
Both estimates follow by rationalizing the square roots.
Set $h=\alpha(1-\alpha)$, $l=1-2\alpha$,
$\eta=x_0-\alpha n$ and $w_j=x_j-\alpha S_j$.
Then $w_j=\eta-(p-\alpha(p-q))j$, with the coefficient of
$j$ at least one in absolute value, and
\[
 Z_j=(hn+l\eta)\rho(S_j,t)-w_j^2\rho(S_j,t)/S_j
\]
because $q\alpha^2=p(1-\alpha)^2$.
Each downward step up to $J$ has size
$O_{\dd,K}(n^{-1/2})$ by the two estimates. At $J$ the subtracted
term is at least $K^2$, whereas the first term has increased by at
most $O_{\dd}(K+1)$. Fixing $K$ sufficiently large makes
$Z_J\le Z_0-1$. Choose $z=\lfloor Z_0\rfloor$ and stop just
before the first strict crossing below $z$, or at equality.
We have $0\le Z_j-z\ll_{\dd} n^{-1/2}$.

Here is a quantitative comparison that will also apply to finer
roundings. Write $S=x+y$, $Z=xy\rho(S,t)/S$ and
$\gamma=\min(\alpha,1-\alpha)/4$. Along our path
$n/2\le S\le n$ and $x,y\ge\gamma n$ for large $n$, since
$n-S$ and $|x-\alpha S|$ are $O_{\dd}(\sqrt n)$.
Put $r=\sqrt n$ and $v_*=\sqrt{S+t^2}-t$. Then
$r/4\le v_*\le r$, $v_*^2 Z=xy$ and $Z\ge\gamma^2 n$.
When $\gamma r\ge4$ we have
$v_*^2-y=x-2v_*t\ge\gamma n/2$. Hence
$x-Z=x(v_*^2-y)/v_*^2\ge\gamma^2 n/2$ and the same bound
holds for $y-Z$.

For any $0\le Z-z\le\gamma^2 n/2$ we therefore have
$0<\gamma^2 n/2\le z\le Z<\min(x,y)$. Moreover,
\begin{equation}\label{eq:margin}
 0\le t-G\le\frac{16(Z-z)}{\gamma^2\sqrt n}.
\end{equation}
Indeed, put $u_0=\sqrt{xy/z}\ge v_*$, and write
$\sigma=(S-u_0^2)/(2u_0)$, so $G=\sigma_+$.
Since $v_*\ge t$ for large $n$,
\[
 0\le t-\sigma=\frac{(u_0-v_*)(u_0+v_*+2t)}{2u_0}
 \le2(u_0-v_*).
\]
Using $(u_0-v_*)(u_0+v_*)z=v_*^2(Z-z)$ gives
$u_0-v_*\le8(Z-z)/(\gamma^2 r)$ and proves \eqref{eq:margin}.

At the crossing, $Z_j-z=O_{\dd}(n^{-1/2})$, so \eqref{eq:margin}
gives $t-G=O_{\dd}(n^{-1})$. We also have
$S=n+O_{\dd}(\sqrt n)$ and $E=c+O_{\dd}(1/n)$ by the identity
for $E-c$. Thus \eqref{eq:shift-identity} gives
$G'\ge t-c/\sqrt n-O_{\dd}(1/n)$, also immediate if $G=0$.
Grouping the center with the lightest leaf proves $H_n(t)\ge G'$.
Section~\ref{sec:positive-length} applies \eqref{eq:margin} to finer roundings.

The upper bound for positive $H_n(t)$ and the lower construction
place the first increase at $t=c/\sqrt n+O_{\dd}(1/n)$.
Squaring gives the stated length. On $[\sqrt u,\sqrt v]$ the
comparison function has slope one for large $n$. Each constant
interval therefore has length $O_{\dd}(1/n)$ in $t$, which proves
the linear lower bound.
\end{proof}

\paragraph{Reading the jumps from the finite maximum.}
For $x\ge y\ge z$ put $S=x+y$, $g_0=g(x,y,z)$,
$g_1=g(x+p,y+q,z)$ and $a=\lfloor g_0\rfloor$.
For $0\le\theta<1$, a triple with $S+a\le n$ contributes
$g_1-a$ to the maximum for $F(n+\theta)-n-R$ from
$\theta=g_0-a$ onwards. Earlier, if eligible, its contribution
is $g_1-a-1<0$ since $g_1\le g_0$. The baseline is nonnegative
since $\kap(n)=\Psi(m,R,n)\ge n+R$ by a triangle cut.
There are at most $(n+1)^3$ triples to check.
For $n\ge2m$ the baseline is zero. Thus on this range the
normalized curve is independent of $m$ for fixed $p,q$, and
is nondecreasing in $n$ at each fixed $\theta$, since the set
of eligible events only grows.

\subsection{Counting jumps and localizing the maximizers}\label{sec:jump-counts}

For $0\le u<v\le1$ let $J_n(u,v)$ count the jumps of $F$ in $(n+u,n+v)$.
A finer approximation on sets of uniformly positive length improves
the linear lower bound in Theorem~\ref{thm:three-leading}.

\begin{theorem}\label{thm:superlinear}
Let $b=3$. For fixed $0<u<v<1$ and all sufficiently large integers~$n$,
\[
 n^{11/10}\ll_{\dd,u,v} J_n(u,v)\le J_n(0,1)\ll_{\dd} n^{7/4}.
\]
If $pq$ is a square, the lower bound improves to
$n^{7/6}\ll_{\dd,u,v}J_n(u,v)$.
\end{theorem}

For the upper bound we count possible maximizing triples over the
whole unit interval. Section~\ref{sec:positive-length} reduces the lower bounds
in Table~\ref{tab:scales} to one-sided approximation. Sections~\ref{sec:rational-slope}
and~\ref{sec:irrational-slope} treat rational and irrational slopes, respectively.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lll@{}}
\hline
Construction & Height error & Jumps in $(n+u,n+v)$\\
\hline
First crossing, all $p,q$ & $O(n^{-1})$ & $\Omega(n)$\\
Rational slope, $pq$ square & $O(n^{-7/6})$ & $\Omega(n^{7/6})$\\
Irrational slope, $pq$ nonsquare & $O(n^{-11/10})$ & $\Omega(n^{11/10})$\\
\hline
\end{tabular}
\caption{For fixed $0<u<v<1$, the error is $|H_n-D_n|$ with $D_n$
defined below. The last two rows need this error bound only on sets
of uniformly positive length.}\label{tab:scales}
\end{table}

\paragraph{A second-order comparison.}\label{sec:second-order}
Recall that $G=\sqrt{g_0}$ and $G'=\sqrt{g_1}$.
With $S=x+y$, $B=S+f$ and $k=n-B$, we show that every optimizer
with $H_n(t)>0$ spends the full integer budget $B=n$, so $f=n-S$.
We have $S\gg_{\dd}n$ and $k=O_{\dd}(1)$ by the
lower construction and the coarse bound. All estimates here are
uniform for $0\le t<1$. The same lower construction gives
$G-G'\le c/\sqrt n+O_{\dd}(1/n)$ by comparison of squares.
Hence $E=O_{\dd}(1)$ by \eqref{eq:shift-identity}, since
$Eu_0\le S(G-G')+RG$ and $u_0=\sqrt S+O_{\dd}(1)$.

For any bounded $E,G$ with $G>0$, write $b_0=S(D-1)$. We have
$b_0=O(1)$ and the exact identity
\[
 (S+b_0)(G-V)=E\sqrt S-RG/2+
 E(u_0-\sqrt S+G)-b_0^2G/(2S).
\]
Indeed $2b_0+b_0^2/S=R+2E$. Since
$0\le u_0-\sqrt S+G\le G^2/\sqrt S$, it follows that
\begin{equation}\label{eq:second-shift}
 V=G-E/\sqrt S+RG/(2S)+O(S^{-3/2}),\qquad G'=V_+ .
\end{equation}
The constant depends only on the bounds on $E,G,R$.

For an optimizer with positive height, $k\ge1$ would now give
$t-H_n(t)\ge\sqrt{2}\,c/\sqrt n-O_{\dd}(1/n)$, contradicting
the lower construction for large $n$. Hence $k=0$ and $B=n$.
Since $S\le n$ and $c\ge(Rt/2)(1/\sqrt S+1/\sqrt n)$
for large $n$, factoring $1/S-1/n$ gives
$-c/\sqrt S+Rt/(2S)\le-c/\sqrt n+Rt/(2n)$. Consequently
\begin{equation}\label{eq:second-bound}
 0<H_n(t)\le t-c/\sqrt n+Rt/(2n)+O_{\dd}(n^{-3/2})
 \quad\text{if }H_n(t)>0 .
\end{equation}
Putting $D_n(t)=(t-c/\sqrt n+Rt/(2n))_+$, the lower construction
and this bound give
$D_n(t)-O_{\dd}(n^{-1})\le H_n(t)\le D_n(t)+O_{\dd}(n^{-3/2})$.
Squaring the leading approximation gives, uniformly for $0\le\theta<1$,
\[
 n+\theta+R-F(n+\theta)=2\sqrt{pq\theta/n}+O_{\dd}(n^{-1}).
\]
Indeed, clipping a negative $\sqrt\theta-c/\sqrt n$ changes its
square by at most $c^2/n$. On the scale $\theta=r/n$, the height
is $O_{\dd,V}(n^{-1/2})$ for $0\le r\le V$ with $V$ fixed.
The squared error estimate there improves to
\[
 F(n+r/n)-n-R=(\sqrt r-c)_+^2/n+O_{\dd,V}(n^{-3/2}).
\]

Returning to the optimizer, the bound on $G-G'$ together with
\eqref{eq:second-shift} gives $c\le E\le c\sqrt{S/n}+O(n^{-1/2})$.
In the expression for $E-c$, use
$\sqrt p\,y-\sqrt q\,x=(\sqrt p+\sqrt q)(\alpha S-x)$. It follows that
\begin{equation}\label{eq:loc-count}
 S=n-O(\sqrt n),\qquad |x-\alpha S|=O(n^{3/4}),\qquad
 0<z-xy/S=O(\sqrt n).
\end{equation}
For the last bound use $0<G\le1$ and $Sz-xy=2G\sqrt{xyz}$.
Every interior jump has positive height. At a jump some maximizing
candidate must enter, since there are only finitely many candidates
and any whose input bound was strict would have been available
earlier. Its entry time is $n+g(x,y,z)$ since $B=n$ fixes $f$.
Thus each triple $(S,x,z)$ can account for at most one jump.
Multiplying the three counts in \eqref{eq:loc-count} proves the upper bound.

\subsection{Approximation on sets of positive length}\label{sec:positive-length}
For $0<u<v<1$, fix a nondegenerate closed interval
$I\subset(\sqrt u,\sqrt v)$.
Write $h=\alpha(1-\alpha)$, $l=1-2\alpha$, $w=x-\alpha S$ and
\[
 \rho(S,t)=(\sqrt{1+t^2/S}+t/\sqrt S)^2,\qquad
 Z(S,w,t)=(hS+lw-w^2/S)\rho(S,t).
\]
Fix $0\le\eps\le1/2$. Suppose that for some $\ell_0>0$ and
every sufficiently large $n$ there is a set $E_n\subseteq I$
of outer length at least $\ell_0$ such that each $t\in E_n$
admits integers $S,x,z$ satisfying, uniformly in $n,t$,
\begin{equation}\label{eq:target-count}
 0\le n-S\ll n^{1/2-\eps},\qquad |w|\ll\sqrt n,\qquad
 0\le Z(S,w,t)-z\ll n^{-1/2-\eps}.
\end{equation}
Take $y=S-x$ and $f=n-S$. As before, $n/2\le S\le n$
and $x,y\ge\gamma n$ for large $n$. Thus $0<z\le Z<\min(x,y)$.
By \eqref{eq:margin} we have $0\le t-G\ll n^{-1-\eps}$.
The bound on $|w|$ gives $E=c+O(n^{-1})$.
The first bound in \eqref{eq:target-count} lets us replace
$S^{-1/2}$ by $n^{-1/2}$ in \eqref{eq:second-shift} with error
$O(n^{-1-\eps})$. Grouping the center with the lightest leaf and
using \eqref{eq:second-shift} and \eqref{eq:second-bound} gives
$|H_n(t)-D_n(t)|\ll n^{-1-\eps}$ on $E_n$.

For large $n$ the model $D_n$ is affine of slope at least one on
$I$. Each value of $H_n(t)$ there corresponds to $F(n+u)$ or a
value at a jump in $(n+u,n+v)$, by local finiteness and right
continuity. For each such value the error bound confines the
corresponding good points to an interval of length
$O(n^{-1-\eps})$. These intervals cover $E_n$, so
$\ell_0\ll (J_n(u,v)+1)n^{-1-\eps}$ and hence
$J_n(u,v)\gg n^{1+\eps}$. No regularity of the
choice of integers is needed.

\subsection{Rational slope}\label{sec:rational-slope}
When $pq$ is a square, $\alpha,h,l$ are rational. Choose an
integer $P>0$ clearing their denominators, and set
\[
 \eta=\lfloor\alpha n\rfloor-\alpha n,\quad
 S_j=n-Pj,\quad w=\eta+Pk,\quad J=\lfloor n^{1/6}\rfloor .
\]
For integers $0\le j\le J$ and $k$ this gives integral $x$.
Put $C(S,t)=hS(\rho-1)$, $B_1(S,t)=l(\rho-1)$ and
\[
 z_0=\lfloor hn+l\eta+C(n,t)\rfloor-1,\quad
 v_0=hn+l\eta+C(n,t)-z_0,\quad z=z_0-hPj+lPk .
\]
Then $1\le v_0<2$, $z$ is integral, and $Z-z$ equals
\[
 U_j(w)=v_0+C(S_j,t)-C(n,t)+B_1(S_j,t)w-\rho(S_j,t)w^2/S_j .
\]
Put $N_*=\sqrt n$, $r=\sqrt{(lt)^2+v_0}$,
$W=N_*(lt+r)$ and $E_0=U_0(W)$. Then $1\le r\le2$ and
$|W|\le3N_*$. Since $W/N_*$ solves $v_0+2ltX-X^2=0$,
$N_* E_0=O(1)$. We keep this error in the constant term.

For fixed $M$ and $|w-W|\le MJ$ we have
\[
 N_* U_j(w)=N_*E_0-htPj-2r(w-W)+O_{P,M}(1/J).
\]
Here are details for the error estimate. Write
$T(S)=2t(\sqrt{S+t^2}+t)$, so $\rho=1+T(S)/S$, and put
$G_S(w)=l w(\rho-1)-w^2\rho/S$.
Rationalizing the difference of two square roots gives
\[
 |N_*(T(S_j)-T(n))+tPj|\le Pj(Pj+2)/N_* .
\]
The bounds on $\rho$ from Section~\ref{sec:three-leading} give
$N_*^2|G_{S_j}(w)-G_n(w)|=O_{P,M}(j)$. Expanding the quadratic at
$W$ and using $|T(n)-2N_*t|\le4$ gives
\[
 N_*^2(G_n(w)-G_n(W))+2N_*r(w-W)
 =O\big(|w-W|+|w-W|^2\big).
\]
These estimates suffice since $J^3\le N_*$.

Let $\lambda(t)=ht/(2r)$ and $I=[a,b]$. The integer $z_0$ takes
$O(N_*)$ values. When $s>t$ in $I$ give the same $z_0$,
\[
 r(s)^2-r(t)^2\ge 2hN_*(s-t),
 \qquad \lambda(t)-\lambda(s)\gg_{I,h} N_*(s-t).
\]
Indeed, the first inequality follows from $T(n)$, and the second
by writing $t r(s)-s r(t)=t(r(s)-r(t))-(s-t)r(t)$.
Exclude the points with $|d\lambda-m'|\le1/(J+1)$ for some
integers $1\le d\le\delta J$, $0\le m'\le d$. At fixed $d,m',z_0$
their diameter is $O_{I,h}(1/(JdN_*))$. Thus each $d$ costs
$O_{I,h}(1/J)$ in length, so for fixed sufficiently small
$\delta>0$ at least half of $I$ remains.

For every remaining $t$, Dirichlet approximation supplies coprime
$m',d$ with $\delta J<d\le J$ and $|d\lambda-m'|\le1/(J+1)$.
Given $Y\in\mathbb R$, choose integers $0\le j<d$ and $k$ with
$jm'+kd=\lfloor Yd\rfloor$. Then
$|Y-j\lambda-k|\le(1+1/\delta)/J$.

Choose $M$ larger than $2P+\sup|N_*E_0|$ and let $K/J$ bound
the error in the expansion above. Apply the approximation to
\[
 X=(W-\eta+N_*E_0/(2r))/P,\qquad Y=X-(K+1+1/\delta)/J .
\]
We get $K/J\le H=X-j\lambda-k\le (K+2+2/\delta)/J$. This choice
satisfies $|w-W|\le MJ$ for large $n$, since
$w-W=N_*E_0/(2r)-P(j\lambda+H)$.
The main term for $N_*U_j(w)$ is exactly $2rPH$, so
$0\le Z-z\ll1/(JN_*)$. As $n-S_j\le PJ$, this proves
\eqref{eq:target-count} with $\eps=1/6$, including $p=q$.

\subsection{Irrational slope}\label{sec:irrational-slope}
We use the following elementary lattice fact.
\begin{lemma}\label{lem:box-count}
For a full lattice in $\mathbb R^3$, if the dual lattice has
no nonzero point in $[-2,2]^3$, every translate of $[-1,1]^3$
contains a lattice point.
\end{lemma}
\begin{proof}
Choose a shortest nonzero vector and project the lattice
orthogonally onto its perpendicular plane. Repeat in the projected
group until one dimension remains. The projected group has only
finitely many elements in bounded balls. Indeed, by subtracting a
nearest integer multiple of the chosen vector, any projected point
has a lift with component along that vector at most half its length
in absolute value. This proves finiteness by induction and ensures
existence of shortest vectors in each step. The groups span the
successive subspaces because the initial lattice has full rank.

Write $r_1,r_2,r_3$ for the three shortest lengths. The same lifts
give $3r_i^2/4\le r_{i+1}^2$. The last group consists of integer
multiples of its shortest vector, by nearest-integer rounding.
Dividing this vector by its squared length thus gives a nonzero
dual point. Hence $1/r_3>2$. Lifting in reverse order and rounding
along each removed direction puts a lattice point within squared
distance $\sum_i r_i^2/4<37/144$ of any center.
\end{proof}

Suppose $pq$ is not a square. Then $p>q$ and
$(p-q)l=2\sqrt{pq}-(p+q)$. There is a constant $M\ge1$ such that
$Md\,|j+ld|\ge1$ for all integers $d\ge1,j$. Indeed, writing
$B=(p-q)j-(p+q)d$, the integer $B^2-4pqd^2$ is nonzero.
If $|j+ld|\le1$, factor the difference of squares and use
$|B-2d\sqrt{pq}|\le p-q+4d\sqrt{pq}$. In particular $l$ is irrational.

Take
\[
 U=n^{2/5},\quad V=n^{1/5},\quad E=C_0n^{-3/5},\quad
 S_0=n-2U,\quad w_0=lt\sqrt n .
\]
We approximate $Z$ on $|S-S_0|\le U$, $|w-w_0|\le V$ by the plane
\[
 P(S,w)=h(n+2t^2+2t\sqrt n+t^3/\sqrt n)
   +A(t)(S-n)+lw+(lt)^2,\quad A(t)=h+ht/\sqrt n .
\]
Completing the square, with $Y=\sqrt{S+t^2}$, gives
\[
 P(S,w)-Z(S,w,t)=\frac{ht}{\sqrt n}(Y-\sqrt n)^2
       +\left(\frac{w-lt(Y-t)}{Y-t}\right)^2 .
\]
In the box $|Y-\sqrt n|\le3U/\sqrt n$, $Y-t\ge\sqrt n/2$ and
$|w-lt(Y-t)|\le V+4$. For large $n$, the error lies between
zero and $9U^2/n^{3/2}+100V^2/n\le109 n^{-3/5}$.

Use the lattice consisting of
\[
 (S/U,\ (x-\alpha S)/V,\ (z-A(t)S-l(x-\alpha S))/E),
 \qquad (S,x,z)\in\mathbb Z^3.
\]
Its dual consists of $(U(k+\alpha j+Ad),V(j+ld),Ed)$
for integers $k,j,d$. A nonzero dual point in $[-2,2]^3$ must,
after changing sign if needed, satisfy
\[
 1\le d\le 2/E,\qquad |j+ld|\le 2/V,\qquad
 \|\alpha j+A(t)d\|_{\mathbb R/\mathbb Z}\le2/U .
\]
Here $d=0$ forces $j=k=0$ since $U,V>2$. For large $n$ the
middle condition determines $j$ uniquely if it exists.
For two admissible denominators their positive difference $d'$
has $\|ld'\|_{\mathbb R/\mathbb Z}\le4/V$, so $d'\ge V/(4M)$.
This separation holds also from zero. Consequently
$d\mapsto\lfloor4Md/V\rfloor$ is injective with values between
$1$ and $8M/(VE)$, and the sum of the reciprocals of admissible
$d$ is at most $(4M/V)(1+\ln n)$ when $C_0\ge8M$.
Here $\ln$ denotes the natural logarithm.

For fixed $j,d$ the final condition involves an affine function of
slope $hd/\sqrt n$. Its range on $I$ has length at most $hd/\sqrt n$,
so at most $hd/\sqrt n+3$ integers are relevant. The excluded length
is at most $4/U+12\sqrt n/(Uhd)$ for this $d$. Summation gives
\[
 \frac{32M}{C_0}+\frac{48M}{h}\frac{1+\ln n}{n^{1/10}} .
\]
Choose $C_0\ge\max(109,8M)$ large enough that at least half of $I$
remains for every sufficiently large $n$.
At each remaining $t$, apply Lemma~\ref{lem:box-count} at the center
\[
 \big(S_0/U,w_0/V,(P(S_0,w_0)-A(t)S_0-lw_0)/E-3\big).
\]
The resulting integers satisfy $U\le n-S\le3U$,
$|w-w_0|\le V$ and $2E\le P(S,w)-z\le4E$. Subtracting the plane
error yields $E\le Z-z\le4E$.
This proves \eqref{eq:target-count} with $\eps=1/10$
in the nonsquare case. In the square case, $n^{7/6}\ge n^{11/10}$
for $n\ge1$, so the preceding subsection also gives the general
lower bound. This completes the proof of Theorem~\ref{thm:superlinear}.

\section{Choosing a basis once}\label{sec:order}

\begin{proof}[Proof of Theorem~\ref{thm:order}]
Write $d$ for the ambient dimension. The spaces $W(u)$ of
Lemma~\ref{lem:hull} form a chain, with at most $d+1$ distinct
members because a proper inclusion increases dimension.
Both settings have $m_0=\mu(1)\ge1$, since the all-ones tensor is
a nonzero invariant of rank one. Also $\mu(u)\le d$ by the
coordinate basis.

For each $j=0,\ldots,d$ take a minimum cover $S_j$ of the largest
member of the chain of cost at most $2^j m_0$. It exists because
the chain is finite and $W(1)$ qualifies. This argument also
works at a cut where no largest threshold is available.
Apply the basis selection of Section~\ref{sec:cost} to the nested
sets $\bigcup_{\ell=0}^j S_\ell$.

For $u\ge1$ take the least $j$ with $\mu(u)\le2^j m_0$.
The prefix obtained by this stage covers $W(u)$ and has length
at most
\[
 \sum_{\ell=0}^j 2^\ell m_0=2^{j+1}m_0-m_0 .
\]
When $j=0$, minimality gives exact equality with $m_0$.
Otherwise $2^{j-1}m_0<\mu(u)$, so the displayed bound is
strictly less than $4\mu(u)$. Conversely, the first $P_B(u)$ basis
elements cover all admissible inputs at $u$, so $\mu(u)\le P_B(u)$.
Choose one such basis for each
length. Theorem~\ref{thm:cost} absorbs the factor four in the
exponent for each fixed $s$.
\end{proof}

\begin{proposition}[Relative prefix bounds]\label{prop:relative}
Let $J_N$ be the largest nonnegative integer $j\le N$ such that every
invariant on any prescribed block of asymptotic rank $<2^j$
is constant, uniformly in the field. This maximum exists for large $N$ and $J_N\to\infty$.
In either setting let $Q_N$ be $1$ on a block and $L_N$ on
full words. With the corresponding sequence $\delta_N\to0$
from \cite[Theorem~1.1]{ITR}, the orders of
Theorem~\ref{thm:order} have the following property at all
sufficiently large lengths, uniformly in the field and the
contents. Each invariant $X$ of asymptotic rank $\alpha$
lies in the span of the first $r_X$ basis terms for some $r_X$
satisfying
\[
 \rank_K(X)\le r_X\le Q_N\alpha^{1+\delta_N+2/J_N}.
\]
For $X=0$ take $r_X=0$.
\end{proposition}
\begin{proof}
For any fixed $j$, \cite[Lemma~15.2]{ITR} gives the required
constancy eventually. Thus $J_N$ exists and tends to infinity.
For $1\le u<2^{J_N}$ the cost on a block is one. Restricting
to each block gives a cover by the $L_N$ indicators on full
words, and those indicators themselves are required in the
span. The full cost is therefore $L_N$.

For nonzero $X$ one has $\alpha\ge1$. The earlier basis bound
implies $\mu(u)\le Q_N u^{1+\delta_N}$, since the same prefix
up to this bound covers all inputs below or at $u$. Use
$r_X=P_B(\alpha)$. Below $2^{J_N}$ the new order is exact by
Theorem~\ref{thm:order}. At or above it, the loss of a factor
four is absorbed by $\alpha^{2/J_N}$. In either case membership
in a prefix yields the ordinary rank bound after extension of
scalars.
\end{proof}

\begin{corollary}\label{cor:index}
When $b<2$ we have $J_N=N$ at every length.
If $b\ge2$ and $N\ge\max(9,2+\max_i d_i)$, then
$J_N=\lfloor\log_2(N-1)\rfloor$.
\end{corollary}
\begin{proof}
The first case follows from transitivity on each block. In the
second case every invariant on a block of asymptotic rank below
$h=N-1$ is constant by the block basis, and there is a nonconstant
one at rank $h$ as in Proposition~\ref{prop:first-multi}. Thus the
strict cutoff $2^j$ in the definition works exactly for $2^j\le h$.
Taking the largest such integer $j$ gives the result.
\end{proof}

{\raggedright
\paragraph{Formalization.}
The \href{https://github.com/ixixi/common-generator-thresholds}{source repository}
gives a section guide and verification commands. Lean declarations
are in \texttt{CommonGeneratorThresholds}, using the fixed version
of \cite{ITR} listed below. Start with
\texttt{polynomial\_span\_eq}, \texttt{polynomial\_cost\_bounds}
and \texttt{polynomial\_cost\_rate} for the comparison, and
\texttt{ordered\_competitive} and \texttt{simultaneous\_rate}
for the ordering results.

The proofs use OpenAI Math, FixedPointTheorems and TauCeti,
with versions and credits in the repository.
We prove the seven spectral inputs in \texttt{zhou\_laws},
including the cut and copositivity inequalities, and derive
the four-vertex case of \cite[Corollary~6(i)]{WCLG}.
The separate large-length argument \texttt{first\_transition}
in Section~5 uses no representation theory.
The next ten results lie in the subnamespace \texttt{Verified}
and have the hypotheses of the paper.
See \texttt{phase\_integer}, \texttt{phase\_many} and \texttt{phase\_sharp}
for the general bounds and \texttt{three\_thresholds} for the finite
maximum, plateau and jump counts.
The rational decomposition and the low-degree classification
use the same standard tableau count.
See \texttt{partition\_price}, \texttt{rational\_coefficient} and
\texttt{finite\_transition}, and for more legs see
\texttt{window\_hull}, \texttt{block\_dimension} and \texttt{multi\_growth}.
Run the verification command in the README to print each listed
theorem's type, proof and axiom dependencies.\par}

\paragraph{Acknowledgments.}
OpenAI Codex assisted with the proofs, Lean formalization and writing.
ChatGPT proposed the questions and initial arguments, including the
construction using private positions, the shared-edge comparison and the study of fractional jumps.

\end{document}